\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,graphicx,enumitem,xcolor,adjustbox}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{openproblem}{Open problem}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{openproblem}{Open problem}{Open problems}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sym}{\mathbb{S}}
\newcommand{\Ot}{\widetilde{O}}
\newcommand{\nb}{N}                 
\newcommand{\tw}{\mathrm{tw}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\GS}{\textsf{GS22}}
\DeclareMathOperator{\tr}{tr}

\title{Low-Treewidth Semidefinite Programming, Revisited:\\
Bag Compression and Low-Rank Newton-Matrix Maintenance}
\author{Xiaoyu Li\\ UNSW Sydney\\ \texttt{xiaoyulics@gmail.com}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We study semidefinite programs over $n\times n$ matrices whose \emph{SDP graph}---the aggregate
sparsity graph in which every constraint matrix forms a clique---has a given tree decomposition
with bags of size at most $\tau$. Robust interior-point methods for this class spend time
(number of blocks)$\,\times\,$(refreshes per block)$\,\times\,$(cost per refresh). The best bound
known, due to Gu and Song (2022), is $n\cdot\sqrt\tau\cdot\tau^{2\omega}=\Ot(n\tau^{5})$, where
$\omega=9/4$. A linear-time \emph{bag compression} reduces the number of blocks to $O(n/\tau)$ and
gives $\Ot(n\tau^4)$. We then show that the Newton matrix need not be built from the iterate whose
refreshes it tracks: any blockwise spectral approximation suffices. Low-rank maintenance of this
approximation cuts the amortized cost per refresh from $\tau^{2\omega}$ to $\tau^4$ and gives
$\Ot(n\tau^{3.5})$. Improving $3.5$ for the whole class would beat every known dense SDP solver
for $\Theta(n^2)$ constraints. With $m$ constraints that can be charged evenly to the bags, the
analogous barrier is $m\tau^{2\omega-2}$. For MaxCut-type SDPs one Newton step on the sparse
completion cone meets this barrier. For two lazy Newton-matrix schemes we show where the expected
gain is lost; this is not a lower bound for lazy methods in general. We also treat
inequality-constrained, decomposable and network-flow SDPs, and test the new lemmas and the effect
of compression numerically. One data-structure step of the low-rank result is argued rather than
re-proved.
\end{abstract}

\newpage
\tableofcontents
\newpage

\section{Introduction}\label{sec:intro}

A semidefinite program in standard form is
\begin{equation}\label{eq:sdp}
  \min_{X\in\Sym^n}\; C\bullet X \quad\text{s.t.}\quad A_i\bullet X=b_i\ (i\in[m]),\qquad X\succeq 0,
\end{equation}
with $C,A_1,\dots,A_m\in\Sym^n$ and $b\in\R^m$. Interior-point methods (IPMs) solve
\eqref{eq:sdp} to accuracy $\epsilon$ with $\log(1/\epsilon)$ dependence. A dense IPM, however,
cannot run in time near-linear in $n$: it handles $n\times n$ matrices, and even the input can
have size $mn^2$. Many SDPs that arise in practice are \emph{sparse}. Examples are relaxations of
graph problems (MaxCut and Max-$k$-Cut~\cite{GW95,FJ97}), the Lov\'asz~$\vartheta$
function~\cite{Lov79}, matrix completion~\cite{CR09}, and power-flow and sensor-network
relaxations~\cite{VA15}. For these SDPs the classical tool is \emph{chordal}, or
\emph{clique-tree}, conversion~\cite{FKMN01,NFFKM03,VA15}. It replaces the big PSD constraint by
one small PSD constraint per clique of a chordal extension of the sparsity pattern, and adds
linear constraints that make overlapping cliques agree.

\paragraph{The low-treewidth regime.}
Following~\cite{ZL21,Zha24,GS22}, we measure structure by the \emph{SDP graph} $G$ of
\eqref{eq:sdp}. It is the graph on $[n]$ that contains an edge for every nonzero off-diagonal
entry of $C$, and it makes $\supp(A_i)$ a clique for every~$i$
(\cref{def:sdpgraph}).\footnote{Zhang~\cite{Zha24} calls this the \emph{extended aggregate
sparsity graph}. He shows that the treewidth of the ordinary aggregate sparsity graph does
\emph{not} control the cost: a diagonal SDP has treewidth zero but can need $\Omega(n^3)$ time per
iteration.} We assume a tree decomposition of $G$ with bags of size at most $\tau$ is given.
Zhang and Lavaei~\cite{ZL21} gave the first guarantee near-linear in $n$:
$\Ot(n^{1.5}\tau^{6.5}\log(1/\epsilon))$, with their dualized clique-tree conversion.
Gu and Song~\cite{GS22} (``\GS'') combined the conversion with the \emph{robust} IPM and the
multiscale-representation data structures of Dong, Lee and Ye~\cite{DLY21}. They obtained
$\Ot(n\tau^{2\omega+1/2}\log(1/\epsilon))$, the first bound that is linear in~$n$.

\paragraph{Where the time goes.}
A robust IPM keeps a sparsely changing approximation $\bar x$ of its iterate and refreshes one
block of $\bar x$ at a time. Its running time is, up to logarithmic factors (\cref{rem:reading}),
\[
\underbrace{n_b}_{\#\text{blocks}}\cdot\underbrace{\sqrt{\nu}}_{\text{refreshes per block}}\cdot
\underbrace{\mathsf B}_{\text{cost per refresh}},
\]
where $\nu$ is the barrier parameter of a block. In \GS, the clique-tree conversion has
$n_b=\Theta(n)$ PSD blocks of size $\tau$, so $\nu=\tau$, and each refresh refactors
$\Theta(\tau^2)$-dimensional Schur-complement blocks, so $\mathsf B=\tau^{2\omega}$. This gives
$n\cdot\sqrt\tau\cdot\tau^{2\omega}=n\tau^{2\omega+1/2}$. This paper improves the first and the
third factor, and then shows that what remains is tied to the dense frontier.

\paragraph{Fewer blocks.}
Every graph of treewidth $<\tau$ has a tree decomposition with $O(n/\tau)$ bags of size $O(\tau)$.
\GS{} build the conversion on $\Theta(n)$ bags, and the block count multiplies the whole running
time. We give a self-contained, linear-time \emph{bag compression} that also keeps the degree at
most~$3$ (\cref{lem:compress}). After compression, the converted program has $O(n\tau)$ variables
and constraints, linear in the size of the sparsity pattern.
\begin{theorem}[Informal version of \cref{thm:main}]\label{thm:intro-main}
An SDP whose SDP graph has a given tree decomposition with bags of size at most $\tau$ can be
solved to accuracy $\epsilon$ in $\Ot\bigl(n\,\tau^{2\omega-1/2}\log(1/\epsilon)\bigr)$ expected
time. If the SDP also has $m_{\le}$ inequality constraints, the time is
$\Ot\bigl(\sqrt{n(n+m_{\le})/\tau}\;\tau^{2\omega}\log(1/\epsilon)\bigr)$.
\end{theorem}
With $\omega=9/4$ (\cref{sec:prelim}), the exponent of $\tau$ drops from $5$ to $4$. At $\tau=n$
the bound equals the dense bound $n^{2\omega+1/2}$ of~\cite{JKLPS20}.

\paragraph{Cheaper refreshes.}
The factor $\mathsf B=\tau^{2\omega}$ arises because the framework builds the Newton matrix from
$\bar x$, so every refresh of $\bar x$ forces a refactorization. We show that the robust IPM
tolerates a Newton matrix built from \emph{any} blockwise spectral approximation of $\bar x$
(\cref{lem:decouple}). The approximation can then be maintained by low-rank updates. Their
amortized cost is controlled by the potential argument of Huang et al.~\cite{HJSTZ22}, extended to
targets that jump (\cref{lem:dyadic,lem:amortize}), and each update propagates along a root path
at the cost of a rectangular product (\cref{lem:pathupdate}).
\begin{theorem}[Informal version of \cref{thm:lowrank}]\label{thm:intro-lowrank}
Under the same assumptions (equality constraints), and with one data-structure step argued
rather than proved in full (\cref{prop:plumbing}), the SDP can be solved in
$\Ot\bigl((n\tau^{2\omega-1}+n\tau^{2\omega(1,1,1/2)-1/2}+n\tau^{3.5})\log(1/\epsilon)\bigr)$
time with high probability, which is $\Ot(n\tau^{3.5}\log(1/\epsilon))$ by $\omega=9/4$ and
$\omega(1,1,1/2)=2$.
\end{theorem}
This matches the cost of solving $n/\tau$ \emph{independent} dense SDPs of dimension $\tau$ with
$\Theta(\tau^2)$ constraints each by~\cite{HJSTZ22}.

\paragraph{How far can the exponent go?}
For the whole class, nothing better is possible without faster dense SDP solvers: an
$n\tau^{c}$ algorithm with $c<3.5$ would solve dense SDPs with $\Theta(n^2)$ constraints in
$o(n^{4.5})$ time, below the bound of~\cite{HJSTZ22} and of the 2026 solvers of Song and
Zhang~\cite{SZ26a,SZ26} (\cref{prop:densebarrier}). The worst case needs $m=\Theta(n\tau)$
constraints. With $m$ constraints that can be charged evenly to the bags (each to a bag that
contains its support), the same reduction gives the barrier $m\tau^{2\omega-2}$, which is
$n\tau^{2.5}$ for $m=\Theta(n)$ (\cref{prop:mbarrier}).
\Cref{sec:fewcons} studies this regime for MaxCut-type SDPs, whose only constraints are
$X_{vv}=b_v$. On the sparse completion cone, which needs no overlap constraints, the barrier part
of every separator Schur complement cancels (\cref{lem:telescope}), and one Newton step costs only
$\Ot(n\tau^{2\omega-2})$ (\cref{prop:newtonstep}). Bags of size $\Theta(\tau^2)$ give a robust IPM
with time $n\tau^{2\omega-1}$ for every value of $\omega$ (\cref{prop:coarse}). We examine two
ways to go below this with lazy updates and show where each loses its expected gain. With dense
blocks, a rank-one change of a block is a full-rank change of its Newton node. With sparse blocks,
the completion barrier is only $\ell_2$-robust across cliques, and regression errors controlled
clique by clique cost a factor $\sqrt N$, which is tight for such errors
(\cref{lem:fisher,lem:robustloss}). These findings concern the two schemes studied; they are not
a lower bound for lazy methods in general (\cref{sec:discussion}).

\paragraph{Further results.}
We prove facts that \GS{} use without proof: the converted program has full row rank
(\cref{lem:rank}), and $m\le n\tau$ (\cref{lem:mbound}). A factor $X=UU^\top$ with
$U\in\R^{n\times O(\tau)}$ is recovered in $O(n\tau^{\omega-1})$ time (\cref{lem:recover}). Both
theorems use a new initialization with matrix slacks (\cref{lem:init}), which fits the cost
analysis of the framework (\cref{app:errata}). The compression improves the bounds for
decomposable and network-flow SDPs by the same factor, and we apply the results to MaxCut,
Max-$k$-Cut, Lov\'asz~$\vartheta$ and matrix completion (\cref{sec:decomposable}). Experiments
(\cref{sec:experiments}) check the new linear-algebra lemmas, simulate the amortized rank bounds,
and show that compression reduces end-to-end solve time of the interior-point solver Clarabel once
$\tau$ is moderately large.

\begin{table}[t]
\centering
\caption{Guarantees for SDPs whose SDP graph has a given tree decomposition with bags of size
$\le\tau$; factors $\log(1/\epsilon)$ and polylogarithmic factors are omitted. The last column
is the exponent of $\tau$ with $\omega=9/4$ and $\omega(1,1,1/2)=2$ (\cref{sec:prelim}).}
\label{tab:results}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Reference & Method & Time & $\tau$-exponent \\
\midrule
Zhang--Lavaei~\cite{ZL21} & dualized clique tree + IPM & $n^{1.5}\tau^{6.5}$ & $6.5$\\
Zhang~\cite{Zha24} & clique tree + IPM, $O(m+n)$ per iteration$^\dagger$ & $(m+n)^{1.5}\,\mathrm{poly}(\tau)$ & ---\\
Gu--Song~\cite{GS22} & clique tree + robust IPM & $n\tau^{2\omega+1/2}$ & $5$\\
\textbf{This paper} (\cref{thm:main}) & compressed clique tree + \GS{} centering framework & $n\tau^{2\omega-1/2}$ & $4$\\
\textbf{This paper} (\cref{thm:lowrank}) & + decoupled low-rank Newton-matrix maintenance & $n\tau^{3.5}$$^\ddagger$ & $\mathbf{3.5}$\\
\midrule
\multicolumn{4}{@{}l}{\emph{Limits}}\\
Benchmark (\cref{sec:limits}) & $n/\tau$ independent blocks via~\cite{HJSTZ22} & $n\tau^{2\omega-1}+n\tau^{3.5}$ & $3.5$\\
Barrier, $m$ constraints (\cref{prop:mbarrier}) & reduction from dense SDP with $\Theta(d^2)$ constraints & $m\tau^{2\omega-2}$ & $2.5$ if $m=\Theta(n)$\\
\midrule
\multicolumn{4}{@{}l}{\emph{MaxCut-type SDPs} ($X_{vv}=b_v$)}\\
One sparse-cone Newton step (\cref{prop:newtonstep}) & completion barrier + HSS & $n\tau^{2\omega-2}$ & $2.5$\\
Robust IPM, coarse bags (\cref{prop:coarse})$^\ddagger$ & bags of size $\Theta(\tau^2)$, no low-rank updates & $n\tau^{2\omega-1}$ & $3.5$\\
\bottomrule
\end{tabular}}

\smallskip
{\footnotesize $^\dagger$\,For constant $\tau$; the per-iteration cost grows polynomially with $\tau$.
$^\ddagger$\,One data-structure step is argued, not re-proved (\cref{prop:plumbing,prop:coarse}). For
\cref{thm:lowrank} the bound is $n\tau^{2\omega-1}+n\tau^{2\omega(1,1,1/2)-1/2}+n\tau^{3.5}$, all
three terms equal to $n\tau^{3.5}$.}
\end{table}

\paragraph{Scope.}
The first improvement is simple. It is an asymptotic improvement with nontrivial constants
(\cref{rem:constants}). Bag compression is folklore in structural graph theory (see
Wood~\cite{Woo25} for a sharp form), and a version of it already appears in \GS{}'s own
linear-programming section (their Lemma~8.5), where it speeds up one Cholesky factorization. The
point is that in the SDP setting the bag count is not a lower-order term: it multiplies the whole
running time. For \cref{thm:main} we use the cost bound of \GS's centering framework as a black
box, per centering call (\cref{thm:framework}), and state its hypotheses exactly. \Cref{thm:lowrank}
has to open the box. We prove its new ingredients in full, and we flag the one step that we only
argue (\cref{prop:plumbing}). Dong, Goranci, Li, Sachdeva and Ye~\cite{DGLSY24} later recovered the
low-treewidth LP results of~\cite{DLY21,GS22} with much simpler data structures, and we expect their
machinery to transfer as well.

\paragraph{Related work.}
\emph{Dense SDP.} Cutting-plane methods~\cite{LSW15,JLSW20}, the log-barrier IPM of Jiang
et al.~\cite{JKLPS20}, which runs in $\Ot(\sqrt n(mn^2+m^\omega+n^\omega))$, and the robust IPM of
Huang et al.~\cite{HJSTZ22}, which runs in $\Ot(m^\omega+m^{2.25})$ for $m=\Omega(n^2)$. Very
recently, Song and Zhang~\cite{SZ26} broke the $n^{3.5}$ barrier for $m=\Theta(n)$.
\emph{Structured LP.} Dong, Lee and Ye~\cite{DLY21} gave $\Ot(n\tau^2)$ for LPs of treewidth
$\tau$; \GS{} gave $\Ot(n\tau^{(\omega+1)/2})$. Dong et al.~\cite{DGLSY24} handled separable LPs
and simplified the data structures. Dong and Ye~\cite{DY24} gave $\Ot(m\sqrt\tau)$ for
min-cost flow on graphs of treewidth $\tau$. We do not discuss LPs further.
\emph{Practice.} Chordal conversion is a standard tool in practical solvers
(SparseCoLO~\cite{NFFKM03}, CDCS, COSMO). In practice it is used together with \emph{clique
merging} heuristics~\cite{NFFKM03,SAV14,GCG20}, which trade fewer, larger cliques against fewer
overlap constraints. \Cref{lem:compress} is a merging rule with a \emph{worst-case} guarantee, and
our analysis explains in complexity-theoretic terms why merging must happen.

\paragraph{Organization.}
\Cref{sec:prelim} gives definitions and the black-box framework. \Cref{sec:compress} proves the
compression lemma and sets up the linear-size conversion. \Cref{sec:main} proves the first
theorem, and \cref{sec:lowrank} the second. \Cref{sec:limits} shows that the exponent $3.5$ is
optimal for the class unless dense SDP solvers improve, and derives the barrier for few
constraints. \Cref{sec:fewcons} studies MaxCut-type SDPs on the sparse cone and explains where
robust IPMs stop. \Cref{sec:decomposable} gives extensions and applications,
\cref{sec:experiments} reports experiments, and \cref{sec:discussion} collects open problems.
\Cref{app:errata} contains notes on \GS, and \cref{app:init} the matrix-slack initialization.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Notation.}
$[n]=\{1,\dots,n\}$. $\Sym^n$ is the space of symmetric $n\times n$ matrices, and
$A\bullet B=\tr(A^\top B)$. For $J\subseteq[n]$, $X_{JJ}$ is the principal submatrix indexed by
$J$. $\omega$ is the matrix multiplication exponent, and $\omega(a,b,c)$ is the exponent of
multiplying an $N^a\times N^b$ matrix by an $N^b\times N^c$ matrix. It is invariant under permuting
$(a,b,c)$.

\emph{The exponent.} $\omega=9/4$ over every field: the upper bound is due to
OpenAI~\cite{OAI26a}, extended to every field by Amanov, van den Berg and
Zuiddam~\cite{AvdBZ26} and made constructive by Pass~\cite{Pas26}. The matching lower bound
is~\cite{OAI26b}. For rectangular products, $\omega(1,1,\kappa)=2$ for $\kappa\le\frac12$ and
$\omega(1,1,\kappa)\le1+\kappa+\frac1{4\kappa}$ for $\kappa\ge\frac12$~\cite{Uzn26,AvdBZ26}; in
particular $\omega(1,1,\frac12)=2$. We write exponents symbolically and then substitute these
values. Only the upper bounds enter our running times.
$T_{\mathrm{mat}}(d)=O(d^\omega)$ is the time to multiply two $d\times d$ matrices.
$\Ot(\cdot)$ hides factors $\mathrm{polylog}(n)$ and $\tau^{o(1)}$; the $\tau^{o(1)}$ factors come
from fast and stable QR factorization~\cite{DDH07}, as in \GS.

\begin{definition}[Tree decomposition]\label{def:td}
A \emph{tree decomposition} of a graph $G=(V,E)$ is a tree $\T$ together with bags
$J_x\subseteq V$, one for each node $x\in V(\T)$, such that
(i)~$V=\bigcup_x J_x$;
(ii)~every edge $uv\in E$ satisfies $\{u,v\}\subseteq J_x$ for some $x$; and
(iii)~for every $v\in V$, the nodes $\T_v:=\{x: v\in J_x\}$ induce a connected subtree of $\T$.
Its \emph{bag size} is $\max_x|J_x|$, and its \emph{order} is $|V(\T)|$. The treewidth
$\tw(G)$ is the minimum bag size minus one.
\end{definition}

We use two standard facts. (a)~Every clique of $G$ lies inside some bag (Helly property of
subtrees). (b)~Contracting an edge $xy$ of $\T$ and giving the merged node the bag
$J_x\cup J_y$ gives again a tree decomposition. Hence contracting any partition of $V(\T)$ into
connected parts and taking unions gives a tree decomposition.

\begin{definition}[SDP graph~\cite{GS22}; extended aggregate sparsity graph~\cite{Zha24}]\label{def:sdpgraph}
The SDP graph of \eqref{eq:sdp} is $G=([n],E)$ with
$E=\{uv: u\ne v,\ C_{uv}\ne0\}\cup\bigcup_{i\in[m]}\binom{\supp(A_i)}{2}$, where
$\supp(A)=\{u: A_{u,*}\ne0\}$.
\end{definition}

\begin{assumption}[Standing assumptions; the same as {\GS}, Definition~5.1]\label{ass:main}
(i)~$A_1,\dots,A_m$ are linearly independent.
(ii)~A tree decomposition of the SDP graph with bag size $\le\tau$ is given.
(iii)~Every feasible $X$ satisfies $\|X\|_{\mathrm{op}}\le R$.
(iv)~Some feasible $Z$ satisfies $\lambda_{\min}(Z)\ge r>0$.
\end{assumption}

\paragraph{The black-box framework.}
\GS{} prove a general theorem for block-structured conic programs
\begin{equation}\label{eq:general}
  \min c^\top x\quad\text{s.t.}\quad Ax=b,\qquad x_i\in\mathcal K_i\ (i\in[n_b]),
\end{equation}
where $x=(x_1,\dots,x_{n_b})$ with $x_i\in\R^{n_i}$, $n_{\mathrm{lp}}=\sum_in_i$,
$A\in\R^{m_{\mathrm{lp}}\times n_{\mathrm{lp}}}$, and $\mathcal K_i$ has a $\nu_i$-self-concordant
barrier. The \emph{LP dual graph} has the constraints (rows of $A$) as vertices; two rows are
adjacent if they share a variable block. A \emph{block elimination tree}~\GS[Def.~4.5] is a rooted
tree whose nodes partition the rows into blocks such that the Cholesky factor of any PSD matrix
supported on the LP dual graph has, in block column $i$, nonzero blocks only at the ancestors of~$i$.

\begin{theorem}[{\GS, Theorem~4.3}]\label{thm:framework}
Suppose \eqref{eq:general} has a block elimination tree with block depth $\eta$, block count $m$,
and block sizes $m_i\le m_{\max}$, and suppose $n_{\max}=\max_in_i$ and
$\nu_{\max}=\max_i\nu_i$. Let $T_H$ (resp.\ $T_{H,\max}$) be the time to evaluate all
barrier Hessians (resp.\ one of them). Let $T_n$ and $T_m$ be the times to multiply two
block-diagonal matrices with the variable and constraint block structures, $T_L$ the time to
compute the Cholesky factor of $AHA^\top$, $T_{\Delta L,\max}$ the time to update it when $H$
changes in one diagonal block, and $T_Z$ the time to compute $L^{-1}v_i$ for $m$ vectors $v_i$,
each supported on a root path. Define
\begin{align*}
\mathsf A&:=T_H+T_n+T_L+T_Z+\mathrm{nnz}(A)+\eta\,m_{\mathrm{lp}}m_{\max},\\
\mathsf B&:=T_{\mathrm{mat}}(n_{\max})+T_{\Delta L,\max}+T_{H,\max}+\eta^2m_{\max}^2.
\end{align*}
Under the radius assumptions of \GS[Def.~4.2], for every $0<\epsilon\le1/2$ one can find a
feasible $x$ with $c^\top x\le\mathrm{OPT}+\epsilon\|c\|_2R$ in expected time
\[
\Ot\bigl(\sqrt{n_b\,\nu_{\max}}\cdot\sqrt{\mathsf A\cdot\mathsf B}\cdot\log(R/(r\epsilon))\bigr).
\]
\end{theorem}

\begin{remark}[Reading the formula]\label{rem:reading}
$\sqrt{n_b\nu_{\max}}$ is (an upper bound on) $\sqrt{\kappa}$, where
$\kappa=\sum_i\nu_i$ is the total barrier parameter. Up to logarithmic factors, $\sqrt\kappa$ is
the number of IPM steps. $\mathsf A$ is the cost to rebuild every data structure from scratch, and
$\mathsf B$ is the cost to update after one block of $\bar x$ changes. The geometric mean comes from
balancing restarts against updates. In all our applications $\mathsf A\approx n_b\mathsf B$, so the
bound becomes $\sqrt{\kappa\,n_b}\cdot\mathsf B$. When $\kappa=n_b\nu$ this equals
$n_b\cdot\sqrt\nu\cdot\mathsf B$, which reads: \emph{each block is updated about $\sqrt{\nu}$ times,
and each update costs $\mathsf B$} (see \cref{sec:limits}).
\end{remark}

\section{Bag compression and the linear-size conversion}\label{sec:compress}

\begin{lemma}[Bag compression]\label{lem:compress}
Let $(\T,\{J_x\})$ be a tree decomposition of an $n$-vertex graph $G$ with bag size $\le\tau$,
and let $s\ge1$ be an integer. In $O(|V(\T)|+\sum_x|J_x|)$ time one can compute a tree
decomposition $(\T',\{J'_y\})$ of $G$ with
\begin{enumerate}[label=(\roman*)]
\item order $|V(\T')|\le2(\lfloor n/s\rfloor+1)$;
\item bag size $\le\tau+2(s-1)$;
\item maximum degree $\le3$; and
\item every bag $J'_y$ is the union of the bags of a connected subtree of $\T$.
\end{enumerate}
With $s=\tau$, the result has $O(n/\tau)$ bags of size $\le3\tau$.
\end{lemma}

\begin{proof}
\emph{Step 1: binarize.} Root $\T$ anywhere. Let $x$ be a node with children
$c_1,\dots,c_d$, $d>2$. Replace $x$ by a chain $x=x^{(1)},x^{(2)},\dots,x^{(d-1)}$ of copies
with $J_{x^{(j)}}=J_x$: copy $x^{(j)}$ ($j<d-1$) gets the children $c_j$ and $x^{(j+1)}$, and
$x^{(d-1)}$ gets the children $c_{d-1},c_d$. Contracting the chain gives back $\T$, so the result
is a tree decomposition (fact (b) applied in reverse: each $\T_v$ stays connected). Now every
node has at most two children.

\emph{Step 2: weights.} For a node $x$ with parent $p(x)$, let
$I(x):=J_x\setminus J_{p(x)}$, and let $I(\text{root}):=J_{\text{root}}$. Set $w(x):=|I(x)|\le\tau$.
For $v\in V$ let $t(v)$ be the topmost node of the subtree $\T_v$. We have $v\in I(x)$ if and only
if $x=t(v)$: if $x\ne t(v)$ and $v\in J_x$, then $p(x)\in\T_v$ because $\T_v$ is connected and
contains the ancestor $t(v)$. Hence the sets $I(x)$ partition $V$, and $\sum_xw(x)=n$.

\emph{Step 3: cluster.} Process the nodes bottom-up. Call a node \emph{closed} if it is the top
of a finished cluster. For each node $x$ set
$\rho(x):=w(x)+\sum\{\rho(c): c\text{ a child of }x\text{ that is not closed}\}$. If
$\rho(x)\ge s$ or $x$ is the root, close $x$: its cluster $C_x$ consists of $x$ and, recursively,
the clusters-in-progress of its open children; reset $\rho(x):=0$ for the parent. Otherwise pass
$\rho(x)$ up. By induction, every cluster is connected and contains its top. The clusters
partition $V(\T)$. The weight of a cluster is $\rho(x)$ at the moment it closes. Open children
carry $\rho<s$, so a cluster has weight at most $\tau+2(s-1)$. Every cluster except the root's
has weight at least $s$, and the weights of distinct clusters are disjoint parts of
$\sum_xw(x)=n$. Hence there are at most $\lfloor n/s\rfloor+1$ clusters.

\emph{Step 4: contract.} Contract every cluster $C$ to one node with bag
$J'_C:=\bigcup_{x\in C}J_x$. By fact~(b) this is a tree decomposition, and (iv) holds. Let $t$ be
the top of $C$. We claim $J'_C\subseteq J_t\cup\bigcup_{x\in C\setminus\{t\}}I(x)$. Take
$v\in J_x$ with $x\in C$. If $t(v)\in C$, then $v\in I(t(v))$, and $t(v)=t$ implies $v\in J_t$.
Otherwise $t(v)$ is a proper ancestor of $t$, because it is an ancestor of $x$ outside the
connected set $C$ whose top is $t$. Then $t$ lies on the path from $x$ to $t(v)$, which lies in
$\T_v$, so $v\in J_t$. Hence $|J'_C|\le\tau+\sum_{x\in C\setminus\{t\}}w(x)\le\tau+2(s-1)$, because
$\sum_{x\in C\setminus\{t\}}w(x)$ is the sum of $\rho(c)\le s-1$ over the at most two open
children $c$ of $t$.

\emph{Step 5: binarize again.} Apply Step~1 to the contracted tree. A node with $d>2$ children
gains $d-2$ copies, so the order at most doubles. Every node has at most two children and one
parent, which gives (i)--(iii).

\emph{Running time.} Each $I(x)$ takes $O(|J_x|)$ time with a hash set of the parent bag. The
unions take $O(\sum_x|J_x|)$ time in total. Everything else is linear in $|V(\T)|$.
\end{proof}

\begin{remark}[Constants and the choice of $s$]\label{rem:constants}
Plug a general $s$ into the proof of \cref{thm:main}: $\nb\approx2n/s$ and bag size
$\tau'\approx\tau+2s$. The bound becomes, up to lower-order terms,
$2n\,(\tau+2s)^{2\omega+1/2}/s$. This is minimized at $s=\tau/(4\omega-1)$, which is $\tau/8$ for
$\omega=9/4$, where it is about $49\,n\tau^{2\omega-1/2}$. The uncompressed bound is $n\tau^{2\omega+1/2}$, so in this
cost model the asymptotic gain $\tau$ pays off only once $\tau\gtrsim49$. With $s=\tau$ the
constant is $2\cdot3^{2\omega+1/2}=486$. The ``factor-$\tau$ improvement'' is thus an
asymptotic statement. \Cref{sec:experiments} measures where the crossover happens for a real
solver.
\end{remark}

\begin{remark}
Wood~\cite{Woo25} proves the sharper bound: bag size at most $3k$ with order at most
$\max\{n/k-1,1\}$ when $k\ge\max(\tw(G),1)$. Constant factors in bag size enter our running
times as $3^{2\omega+1/2}$. They are irrelevant asymptotically but matter in practice
(\cref{sec:experiments}). This is why \cref{lem:compress} keeps the parameter $s$ free.
\end{remark}

\begin{lemma}[Number of constraints]\label{lem:mbound}
Under \cref{ass:main}, $m\le n\tau$.
\end{lemma}
\begin{proof}
Let $F$ be the set of unordered pairs $\{u,v\}$, $u\ne v$, that lie together in some bag. By
fact~(a) each $\supp(A_i)$ lies in a bag, so every $A_i$ lies in the space of symmetric matrices
supported on the diagonal and on $F$. That space has dimension $n+|F|$, so linear independence
gives $m\le n+|F|$. Charge each pair $\{u,v\}\in F$, contained in some bag $J_x$, to the vertex
among $u,v$ whose top node is lower. Both $t(u)$ and $t(v)$ are ancestors of $x$, so they are
comparable. If $t(v)$ lies below or at $t(u)$, then $t(v)$ is on the path from $x$ to $t(u)$
inside $\T_u$, so $u\in J_{t(v)}$. Hence $v$ receives at most $|J_{t(v)}|-1\le\tau-1$ charges.
So $|F|\le n(\tau-1)$ and $m\le n\tau$.
\end{proof}

\subsection{The conversion}\label{sec:conversion}

Fix a tree decomposition $(\T,\{J_j\}_{j\in[\nb]})$ of the SDP graph with bag size $\le\tau'$ and
maximum degree $\le3$. Assign each constraint $i$ to a bag $j(i)$ with
$\supp(A_i)\subseteq J_{j(i)}$, which exists by fact~(a). Write the objective as
$C=\sum_jC_j$ with $\supp(C_j)\subseteq J_j\times J_j$: assign each nonzero entry of $C$ to one bag
that contains both of its indices. Consider
\begin{equation}\label{eq:PT}\tag{$P_\T$}
\begin{aligned}
\min\;&\textstyle\sum_{j}C_j\bullet X_j\\
\text{s.t. }& A_i\bullet X_{j(i)}=b_i && i\in[m],\\
& (X_j)_{uv}=(X_k)_{uv} && jk\in E(\T),\ u\le v,\ u,v\in J_j\cap J_k,\\
& X_j\in\Sym^{J_j}_+ && j\in[\nb].
\end{aligned}
\end{equation}
Here we view $C_j,A_i$ as matrices indexed by $J_j$. The second family is the \emph{overlap}
constraints.

\begin{lemma}[Size]\label{lem:size}
\eqref{eq:PT} has $n_{\mathrm{lp}}=\sum_j\binom{|J_j|+1}{2}\le\nb\binom{\tau'+1}{2}$ scalar
variables and at most $m+\sum_{jk\in E(\T)}\binom{|J_j\cap J_k|+1}{2}$ equality constraints.
With the decomposition of \cref{lem:compress} ($s=\tau$, so $\nb=O(n/\tau)$ and $\tau'\le3\tau$),
both counts are $O(n\tau)$.
\end{lemma}
In contrast, with the $\Theta(n)$ bags of size $\tau$ used in \GS{} both counts are
$\Theta(n\tau^2)$, a factor $\tau$ more than the size of the sparsity pattern.

\begin{lemma}[Equivalence and recovery]\label{lem:recover}
\eqref{eq:sdp} and \eqref{eq:PT} have the same optimal value. More precisely:
(a)~if $X$ is feasible for \eqref{eq:sdp}, then $(X_{J_jJ_j})_j$ is feasible for \eqref{eq:PT}
with the same objective value;
(b)~if $(X_j)_j$ is feasible for \eqref{eq:PT}, then one can compute in
$O(\sum_j|J_j|^\omega)=O(\nb\tau'^\omega)$ time a matrix $U\in\R^{n\times\tau'}$ such that
$X:=UU^\top$ is feasible for \eqref{eq:sdp}, satisfies $X_{J_jJ_j}=X_j$ for all $j$, and has the
same objective value.
\end{lemma}
\begin{proof}
(a) is immediate. For (b), which is the constructive form of the chordal completion theorem of
Grone et al.~\cite{GJSW84} and Dancis~\cite{Dan92}, process the bags in BFS order from the root.
At the root, factor $X_{\mathrm{root}}=U_{J}U_{J}^\top$ with $U_J$ of width $\tau'$. At a
bag $j$ with parent $k$, let $S=J_j\cap J_k$ (rows $U_S$ already fixed) and $Q=J_j\setminus S$.
Write $X_j=\begin{psmallmatrix}X_{SS}&X_{SQ}\\X_{QS}&X_{QQ}\end{psmallmatrix}$. Set
$U_Q:=X_{QS}X_{SS}^{+}U_S+W$, where $WW^\top=X_{QQ}-X_{QS}X_{SS}^+X_{SQ}\succeq0$ and the columns
of $W^\top$ lie in $\mathrm{range}(U_S^\top)^\perp$. This is possible because that complement
has dimension $\tau'-\mathrm{rank}(X_{SS})\ge\mathrm{rank}(X_j)-\mathrm{rank}(X_{SS})$, which is
at least the rank of the Schur complement. Since
$\mathrm{range}(X_{SQ})\subseteq\mathrm{range}(X_{SS})$, we get $U_QU_S^\top=X_{QS}$ and
$U_QU_Q^\top=X_{QQ}$. By the running-intersection property, every vertex is fixed exactly once,
at its top bag, so $UU^\top$ agrees with every $X_j$. It satisfies every $A_i$, and its
objective equals $\sum_jC_j\bullet X_j$. Each bag costs $O(|J_j|^\omega)$.
\end{proof}

\begin{lemma}[Full row rank]\label{lem:rank}
Under \cref{ass:main}(i), the constraint matrix of \eqref{eq:PT} has full row rank. This holds
for any tree decomposition, including one with repeated (copied) bags.
\end{lemma}
\begin{proof}
Fix an entry $\{u,v\}$, with $u=v$ allowed. The bags that contain both $u$ and $v$ form
$\T_u\cap\T_v$, a subtree; call it $\T_{uv}$. The overlap constraints for $\{u,v\}$ are exactly
$x^{(j)}_{uv}-x^{(k)}_{uv}=0$ for the edges $jk$ of $\T_{uv}$, where $x^{(j)}_{uv}$ is the copy of
entry $uv$ in bag $j$. These are the edge rows of the incidence matrix of a tree, hence linearly
independent. Different entries involve disjoint variables. Now suppose
$\sum_i\alpha_i\,(A_i\bullet X_{j(i)})+\sum\beta\cdot(\text{overlap rows})\equiv0$. Apply the
linear map that sums, for each entry $\{u,v\}$, the coefficients of all its copies. The overlap
rows map to zero, and the remaining functional is $\sum_i\alpha_iA_i$ as a matrix on $\Sym^n$.
Linear independence gives $\alpha=0$, and then $\beta=0$ by the first part.
\end{proof}

\begin{lemma}[LP dual graph; cf.\ {\GS, Lemmas 5.5 and 6.3}]\label{lem:dualtd}
Let $B_j$ consist of the constraints $i$ with $j(i)=j$ together with all overlap constraints on
tree edges incident to $j$. Then $(\T,\{B_j\})$ is a tree decomposition of the LP dual graph of
\eqref{eq:PT}, and
$|B_j|\le\binom{\tau'+1}{2}+3\binom{\tau'+1}{2}=O(\tau'^2)$. Consequently, there is a block
elimination tree with at most $\nb$ blocks, block size $O(\tau'^2)$, and block depth
$\eta=O(\log\nb)$.
\end{lemma}
\begin{proof}
Two constraints that share the variable block $X_j$ both lie in $B_j$. A constraint $i$ lies only
in $B_{j(i)}$, and the overlap rows of an edge $jk$ lie in $B_j$ and $B_k$, which are adjacent.
The bound on the number of constraints assigned to $j$ follows from linear independence, as in
\cref{lem:mbound} restricted to $\Sym^{J_j}$. The degree is at most $3$. The block elimination
tree is \GS's Algorithm~15 (centroid recursion on $\T$), whose proof (their Lemma~6.3) uses only
that $(\T,\{B_j\})$ is a tree decomposition with $\nb$ bags.
\end{proof}

\begin{remark}
\GS's definition of $B_j$ also contains the constraints of neighbouring bags. That is harmless
but unnecessary.
\end{remark}

\section{Fewer blocks: the main theorem}\label{sec:main}

\begin{theorem}[Main theorem]\label{thm:main}
Under \cref{ass:main}, for every $0<\epsilon\le\frac12$ there is a randomized algorithm that
outputs $U\in\R^{n\times3\tau}$ such that $X=UU^\top$ satisfies $A_i\bullet X=b_i$ for all $i$
and $C\bullet X\le\mathrm{OPT}+\epsilon\|C\|_2R$. Its expected running time is
\[
\Ot\Bigl(n\,\tau^{2\omega-1/2}\,\log\tfrac{R}{r\epsilon}\Bigr).
\]
Suppose that, in addition, there are $m_\le$ inequality constraints $A_i\bullet X\ge b_i$, where
each $\supp(A_i)$ is a clique of the SDP graph and the inequality matrices are also linearly
independent. Then the running time is
$\Ot\bigl(\sqrt{(n+m_\le)\,n/\tau}\;\tau^{2\omega}\log\frac{R}{r\epsilon}\bigr)$. This bound is
$\Ot(n\tau^{2\omega-1/2})$ when $m_\le=O(n)$, and at most $\Ot(n\tau^{2\omega})$ in general,
because $m_\le\le n\tau$.
\end{theorem}

\begin{lemma}[Parameters]\label{lem:params}
Apply \cref{lem:compress} with $s=\tau$, so that $\nb=O(n/\tau)$, $\tau'\le3\tau$, and the
degree is at most $3$, and formulate \eqref{eq:PT}. Each $X_j$ is a variable block with
$\mathcal K_j=\Sym^{J_j}_+$ and the log-det barrier. The parameters of \cref{thm:framework}
then satisfy:
\[
\begin{array}{llll}
n_b=O(n/\tau), & n_{\mathrm{lp}}=O(n\tau), & n_{\max}=O(\tau^2), & \nu_{\max}=O(\tau),\\
m=O(n/\tau), & m_{\mathrm{lp}}=O(n\tau), & m_{\max}=O(\tau^2), & \eta=O(\log n),\\
\mathrm{nnz}(A)=O(n\tau^3), & T_Z=\Ot(n\tau^3), & \multicolumn{2}{l}{T_n,T_m,T_H,T_L=\Ot(n\tau^{2\omega-1}),}\\
\multicolumn{4}{l}{T_{H,\max},T_{\Delta L,\max}=\Ot(\tau^{2\omega}).}
\end{array}
\]
\end{lemma}
\begin{proof}
The quantities $n_b,n_{\mathrm{lp}},n_{\max},m_{\mathrm{lp}}$ come from \cref{lem:size}.
$\nu_{\max}=\max_j|J_j|$ is the parameter of the log-det barrier~\cite{NN94}. The values of
$m,m_{\max},\eta$ come from \cref{lem:dualtd}. Each $X_j$ appears in $O(\tau^2)$ rows, and each row
has $O(\tau^2)$ nonzeros, so $\mathrm{nnz}(A)=O(\nb\tau^4)=O(n\tau^3)$. The remaining bounds are
those of \GS, Lemma~6.2(vii)--(xi), with $\nb$ in place of $n_{\mathrm{sdp}}$. Their proofs (via
\GS's Lemmas~4.9, 6.4 and~6.5) are per-block computations on $O(\tau^2)$-sized blocks, summed over
the $\nb$ blocks along an elimination tree of depth $O(\log\nb)$. For example,
$T_L=\Ot(m\cdot m_{\max}^\omega)=\Ot(\nb\tau^{2\omega})$ by their Lemma~6.4,
$T_{\Delta L,\max}=\Ot(\tau^{2\omega})$ by their Lemma~6.5, and
$T_Z=O(\eta^2mm_{\max}^2)=\Ot(\nb\tau^4)$ by their Lemma~4.9.
\end{proof}

The robust IPM needs a central starting point. We obtain it with matrix slacks of the
common weight (\cref{lem:init} in \cref{app:init}), which fit the cost analysis of the
framework.

\begin{proof}[Proof of \cref{thm:main}]
\emph{Equalities only.} By \cref{lem:params} and $\omega\ge2$,
\[
\mathsf A=\Ot\bigl(\nb\tau^{2\omega}+\nb\tau^4\bigr)=\Ot(\nb\tau^{2\omega}),\qquad
\mathsf B=\Ot\bigl(\tau^{2\omega}+\tau^4\bigr)=\Ot(\tau^{2\omega}).
\]
\Cref{thm:framework} gives time
\[
\Ot\Bigl(\sqrt{\nb\cdot\tau}\cdot\sqrt{\nb\tau^{2\omega}\cdot\tau^{2\omega}}\Bigr)
=\Ot\bigl(\nb\,\tau^{2\omega+1/2}\bigr)=\Ot\bigl(n\,\tau^{2\omega-1/2}\bigr).
\]
We use the framework per centering call. The cost analysis of \GS{} (their Theorem~4.4 and
Lemma~4.38) bounds one call of Algorithm~20 with CentralPathMaintenance, on a program with a
common weight $w$ and a central starting point, by the formula of \cref{thm:framework}. We run
this procedure twice. First we run it on the
program of \cref{lem:init}, which has $3\nb$ blocks of the same type and the common weight
$w=\nu_{\max}$, so the parameters of \cref{lem:params} change only by constant factors. Then we
run it on \eqref{eq:PT}. This replaces \GS's scalar-slack initialization (see \cref{app:errata}). For
inequality constraints, the grouped slack blocks of weight $w$ get scalar auxiliary slacks of the
same weight in the same way. The framework needs full row rank (\cref{lem:rank}) and the inner
and outer radii of \eqref{eq:PT}. These transfer from \cref{ass:main}(iii)--(iv) as in \GS, Section~5: the
restriction of $Z$ to each bag has $\lambda_{\min}\ge r$, and the radii change by factors
polynomial in $n$, which enter only the logarithm. \Cref{lem:recover}(b) recovers $U$ in
$O(\nb\tau^\omega)$ additional time. To get a narrower factor $U\in\R^{n\times\tau}$, first
restrict each compressed block to the original bags it contains; the restrictions satisfy the
overlap constraints of the original decomposition. Then run the recovery on the original
decomposition, at cost $O(\sum_x|J_x|^\omega)$. Exact feasibility $A_i\bullet X=b_i$ is inherited from the
guarantee of \cref{thm:framework}, exactly as in \GS.

\emph{Inequalities.} Introduce a slack variable $v_i\ge0$ for each inequality, and assign
inequality $i$ to a bag $j(i)$ with $\supp(A_i)\subseteq J_{j(i)}$. By linear independence
(\cref{lem:mbound}, and its restriction to $\Sym^{J_j}$), $m_\le\le n\tau$, and each bag receives
at most $\binom{3\tau+1}{2}$ inequalities. So the bags $B_j$ of \cref{lem:dualtd} keep size
$O(\tau^2)$, and $m_{\max}$, $\eta$ and $\mathsf B$ do not change. Group the slacks of each bag
into blocks of at most $\tau$ coordinates; each block is a nonnegative orthant with the log
barrier, so $\nu\le\tau$. Slacks only create adjacencies among rows of the same bag. This adds at
most $\nb+m_\le/\tau$ variable blocks, so $n_b=O((n+m_\le)/\tau)$ and $n_b\nu_{\max}=O(n+m_\le)$.
The new blocks add $O((m_\le/\tau)\,T_{\mathrm{mat}}(\tau))=O(n\tau^{\omega})$ to $T_n$ and $T_H$,
which is $O(\nb\tau^{2\omega})$. Hence $\mathsf A=\Ot(\nb\tau^{2\omega})$, and the time is
$\Ot(\sqrt{n+m_\le}\cdot\sqrt{\nb}\,\tau^{2\omega})$.
\end{proof}

\begin{remark}[Comparison with \GS]
The \GS{} proof of their Theorem~6.1 is the same computation with $\nb$ replaced by
$n_{\mathrm{sdp}}$: they obtain $\Ot(n_{\mathrm{sdp}}\tau^{2\omega+1/2})$. Their reduction
(Section~5.2) asserts $n=O(n_{\mathrm{sdp}})$ bags and never compresses. For inequalities, their
Section~5.5 still yields $\Ot(n\tau^{2\omega+1/2})$, because with $\Theta(n)$ bags the PSD blocks
alone already contribute $\kappa=\Theta(n\tau)$. After compression, the PSD part contributes only
$\kappa=O(n)$. Inequalities can then dominate the barrier parameter, which is why
\cref{thm:main} has a separate term for them.
\end{remark}

\section{Cheaper refreshes: low-rank Newton-matrix maintenance}\label{sec:lowrank}

\Cref{thm:main} uses \cref{thm:framework} as a black box. In that framework, every time a
block $\bar x_j$ is refreshed, the Cholesky factor is updated along a root path at full cost
$T_{\Delta L,\max}=\Ot(\tau^{2\omega})$. Each block is refreshed about $\sqrt\tau$ times, which
gives $(n/\tau)\cdot\sqrt\tau\cdot\tau^{2\omega}$ (\cref{rem:reading}). This section opens
the box. We show that the Newton matrix can be maintained by \emph{low-rank} updates whose
amortized cost matches the block-diagonal benchmark of \cref{sec:limits}.

\begin{theorem}[Low-rank maintenance]\label{thm:lowrank}
Under \cref{ass:main} (equality constraints only), the SDP can be solved, with the same output
guarantee as in \cref{thm:main}, in time
\[
\Ot\Bigl(\bigl(n\tau^{2\omega-1}+n\tau^{2\omega(1,1,1/2)-1/2}+n\tau^{3.5}\bigr)\log\tfrac{R}{r\epsilon}\Bigr),
\]
where $\omega(1,1,\kappa)$ is the exponent of multiplying an $N\times N$ matrix by an
$N\times N^{\kappa}$ matrix. With $\omega=9/4$ and $\omega(1,1,1/2)=2$ (\cref{sec:prelim}), all
three exponents equal $3.5$, so the running time is $\Ot(n\tau^{3.5}\log\frac{R}{r\epsilon})$. We set the failure probability of \GS's sketches to $\delta_{\mathrm{apx}}=n^{-c}$, instead
of their $1/N$. This costs an $O(\log n)$ factor in the sketch dimension. Then both the time
bound and the output guarantee hold with probability $1-n^{-\Omega(1)}$, so the algorithm is
Monte Carlo.
\end{theorem}

Since $\omega(1,1,\frac12)=2$, the bound equals $\nb\cdot\Ot(\tau^{2\omega}+\tau^{4.5})$. That is
the cost of solving $\nb=n/\tau$ \emph{independent} dense SDPs of dimension $\tau$ with
$\Theta(\tau^2)$ constraints by the algorithm of Huang et al.~\cite{HJSTZ22}. So the coupling
between the blocks costs nothing beyond polylogarithmic factors. This holds for every value of
$\omega$, not only for $\omega=9/4$.

\paragraph{Status of the proof.}
The new ingredients are proved in full below: decoupling the Newton matrix from $\bar x$
(\cref{lem:decouple}), a synchronized target sequence (\cref{lem:dyadic}), the amortized
low-rank maintenance against a jumping target (\cref{lem:amortize}), the path-local update of a
tree-structured factorization (\cref{lem:pathupdate}), the cost accounting
(\cref{lem:accounting}), and the matrix-slack initialization (\cref{lem:init}).
\Cref{lem:amortize} reuses one lemma of~\cite{HJSTZ22} verbatim. One
step is \emph{not} proved in full: \cref{prop:plumbing}. It states that the data structures of
\GS{} (ExactDS, ApproxDS, BatchSketch) keep their guarantees when the Newton matrix is built from
a matrix other than $\bar x$, and it gives their costs with the Kronecker structure of the
log-det Hessian. We give the argument but do not repeat the 40 pages of \GS{} that it modifies.
\Cref{thm:main} does not depend on this section.

\subsection{Three observations}

\paragraph{(i) The Newton matrix need not be built from $\bar x$.}
The robust IPM of \GS{} (their Algorithm~20, line~25, which is the interface to the iteration
bound \GS[Theorem~A.1] $=$ \cite[Theorem~A.1]{DLY21}) only needs steps $\delta_x,\delta_s$ with
$A\delta_x=0$, $\delta_s\in\mathrm{Range}(A^\top)$, and
\begin{equation}\label{eq:robuststep}
\bigl\|H^{1/2}\delta_x-(I-P)H^{-1/2}\delta_\mu\bigr\|_2\le\bar\epsilon\alpha,\qquad
\bigl\|\bar t^{-1}H^{-1/2}\delta_s-PH^{-1/2}\delta_\mu\bigr\|_2\le\bar\epsilon\alpha,
\end{equation}
where $H=\nabla^2\phi(\bar x)$, $P=H^{-1/2}A^\top(AH^{-1}A^\top)^{-1}AH^{-1/2}$,
$\delta_\mu=\delta_\mu(\bar x,\bar s,\bar t)$, and $\|\delta_\mu\|_{H^{-1}}\le\alpha$ by the
choice of $\delta_\mu$ (\GS, Algorithm~20, lines~12--13).

\begin{lemma}[Decoupling]\label{lem:decouple}
Let $H,\widetilde H\succ0$ satisfy $e^{-2c}H\preceq\widetilde H\preceq e^{2c}H$ with
$0\le c\le0.1$. Let $M=A\widetilde H^{-1}A^\top$ and define
\[
\delta_x:=\widetilde H^{-1}\delta_\mu-\widetilde H^{-1}A^\top M^{-1}A\widetilde H^{-1}\delta_\mu,\qquad
\delta_s:=\bar t\,A^\top M^{-1}A\widetilde H^{-1}\delta_\mu .
\]
Then $A\delta_x=0$, $\delta_s\in\mathrm{Range}(A^\top)$, and the two left-hand sides of
\eqref{eq:robuststep} are at most $3c\|\delta_\mu\|_{H^{-1}}$ and $6c\|\delta_\mu\|_{H^{-1}}$.
In particular \eqref{eq:robuststep} holds if $c\le\bar\epsilon/6$.
\end{lemma}
\begin{proof}
The first two claims are immediate. Let $\delta_x^\ast$ be the step defined with $H$ in place of
$\widetilde H$, so that $H^{1/2}\delta_x^\ast=(I-P)H^{-1/2}\delta_\mu$ and
$H^{-1/2}(\delta_\mu-H\delta_x^\ast)=PH^{-1/2}\delta_\mu$. Both $\widetilde H\delta_x-\delta_\mu$
and $H\delta_x^\ast-\delta_\mu$ lie in $\mathrm{Range}(A^\top)$. Let $e=\delta_x-\delta_x^\ast$, so
$Ae=0$ and $e\perp\mathrm{Range}(A^\top)$. Then
\[
\|e\|_H^2=e^\top He=e^\top(H-\widetilde H)\delta_x+e^\top(\widetilde H\delta_x-\delta_\mu)-e^\top(H\delta_x^\ast-\delta_\mu)
=e^\top(H-\widetilde H)\delta_x,
\]
so $\|e\|_H\le\|H^{-1/2}(H-\widetilde H)H^{-1/2}\|_{\mathrm{op}}\|\delta_x\|_H\le(e^{2c}-1)\|\delta_x\|_H$.
Since $\widetilde H^{1/2}\delta_x$ is an orthogonal projection of $\widetilde H^{-1/2}\delta_\mu$,
$\|\delta_x\|_H\le e^{c}\|\delta_x\|_{\widetilde H}\le e^{c}\|\delta_\mu\|_{\widetilde H^{-1}}\le
e^{2c}\|\delta_\mu\|_{H^{-1}}$. Hence $\|H^{1/2}\delta_x-(I-P)H^{-1/2}\delta_\mu\|_2=\|e\|_H\le
(e^{2c}-1)e^{2c}\|\delta_\mu\|_{H^{-1}}\le3c\|\delta_\mu\|_{H^{-1}}$ for $c\le0.1$. For the second
quantity, $\bar t^{-1}\delta_s=\delta_\mu-\widetilde H\delta_x$, so
$\bar t^{-1}H^{-1/2}\delta_s-PH^{-1/2}\delta_\mu=H^{-1/2}(H\delta_x^\ast-\widetilde H\delta_x)
=-H^{1/2}e+H^{-1/2}(H-\widetilde H)\delta_x$, whose norm is at most twice the previous bound.
\end{proof}

With the bounded blocks of \cref{lem:init}, the block Hessian is
$\nabla^2\phi(X)=X^{-1}\otimes_sX^{-1}+(\rho-\tr X)^{-2}uu^\top$ with $u=\mathrm{svec}(I)$. Define
$\widetilde H_j:=\widetilde X_j^{-1}\otimes_s\widetilde X_j^{-1}+(\rho-\tr\bar X_j)^{-2}uu^\top$, so the
Kronecker part comes from $\widetilde X_j$ and the rank-one part from $\bar X_j$. If
$e^{-c}\bar X_j\preceq\widetilde X_j\preceq e^{c}\bar X_j$ for every block, then $\widetilde H$
satisfies the hypothesis of \cref{lem:decouple}. The Kronecker parts are within $e^{\pm2c}$ of
each other, because $A\preceq B$ and $C\preceq D$ imply $A\otimes C\preceq B\otimes D$ for PSD
matrices. Adding the same PSD term to both sides preserves this. By Sherman--Morrison,
$\widetilde H_j^{-1}=\widetilde X_j\otimes_s\widetilde X_j-\gamma_jv_jv_j^\top$ with
$v_j=\mathrm{svec}(\widetilde X_j^2)$ and a scalar $\gamma_j$. So the Newton matrix is a sum of
Kronecker terms and one rank-one term per block. Hence the Newton matrix may be built from \emph{any} blockwise spectral
approximation $\widetilde X$ of $\bar X$. Its constant may be smaller than $\bar\epsilon$ only by a
constant factor, and it may change at different times and in different directions than~$\bar X$.

\paragraph{(ii) A spectral approximation can be maintained by low-rank updates.}
This is the idea of~\cite{JKLPS20,HJSTZ22}, which we adapt to a target that jumps
(\cref{lem:dyadic,lem:amortize}).

\paragraph{(iii) A low-rank update costs a rectangular product, not a refactorization.}
A rank-$\rho$ change of $\widetilde X_j$ changes the Newton matrix by rank $O(\rho\tau)$ inside the
rows of $O(1)$ nodes of the elimination tree (\cref{lem:kron}). It changes the factorization only
along their root paths, at cost $\Ot(T_{\mathrm{mat}}(\tau^2,\tau^2,\rho\tau))$
(\cref{lem:pathupdate}). For $\rho=1$ this is $\tau^{2\omega(1,1,1/2)+o(1)}=\tau^{4+o(1)}$,
not the $\tau^5$ of a naive rank-one-at-a-time update, which would cost more than a
refactorization.

\subsection{A synchronized target}

The matrices $\bar X^{(t)}$ maintained by \GS{} change sparsely but at unsynchronized times.
\Cref{lem:amortize} below needs the total Frobenius size of the jumps of its target to be
$\Ot(T)$. So we feed it a coarser sequence $\widehat Y^{(t)}$, whose blocks are refreshed only at
dyadic times. We measure distances between positive definite matrices by the affine-invariant
metric $d(A,B)=\|\log(A^{-1/2}BA^{-1/2})\|_F$. For $\|A^{-1/2}BA^{-1/2}-I\|_F\le1/2$ it is within
a factor $2$ of the local norm $\|A^{-1/2}(B-A)A^{-1/2}\|_F$.

\begin{lemma}[Dyadic target]\label{lem:dyadic}
Let $X^{(t)}$ and $\bar X^{(t)}$, $t=0,\dots,T$, be block-diagonal positive definite matrices with
$d(\bar X_i^{(t)},X_i^{(t)})\le\epsilon_x$ for all $i,t$ and
$\sum_id(X_i^{(t)},X_i^{(t+1)})^2\le\zeta^2$ for all $t$. Fix $\epsilon'\ge4\epsilon_x$. Let
$\widehat Y^{(0)}=\bar X^{(0)}$. For $t\ge1$ let $\nu(t)=\max\{j:2^j\mid t\}$ and
\[
K_t:=\bigcup_{0\le j\le\nu(t)}\bigl\{i:\ d(\bar X_i^{(t-2^j)},\bar X_i^{(t)})\ge\epsilon'\bigr\},
\]
and set $\widehat Y_i^{(t)}=\bar X_i^{(t)}$ for $i\in K_t$ and $\widehat Y_i^{(t)}=\widehat Y_i^{(t-1)}$
otherwise. Then, with $\theta:=2\lceil\log_2(T+1)\rceil\epsilon'$:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $d(\widehat Y_i^{(t)},\bar X_i^{(t)})\le\theta$ for all $i$ and $t$;
\item $|K_t|\le\frac{16}{3}\,4^{\nu(t)}\zeta^2/\epsilon'^2$;
\item each block jump satisfies $d(\widehat Y_i^{(t-1)},\widehat Y_i^{(t)})\le\theta+\zeta+2\epsilon_x$, and
the Frobenius size of the jumps,
$D_t:=\bigl(\sum_i d(\widehat Y_i^{(t-1)},\widehat Y_i^{(t)})^2\bigr)^{1/2}$, satisfies
\[
\sum_{t=1}^TD_t\le 2.31\,\frac{\zeta}{\epsilon'}\,(\theta+\zeta+2\epsilon_x)\,T(\log_2T+1).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Fix $i$ and $t$, and let $s\le t$ be the last time at which $i$ was refreshed ($s=0$ if never),
so $\widehat Y_i^{(t)}=\bar X_i^{(s)}$. Write $(s,t]$ as a disjoint union of at most
$2\lceil\log_2(T+1)\rceil$ aligned dyadic intervals $(a-2^j,a]$ with $2^j\mid a$ and $s<a\le t$.
At time $a$ the rule examined the window $(a-2^j,a]$ for block $i$ and did not refresh it, so
$d(\bar X_i^{(a-2^j)},\bar X_i^{(a)})<\epsilon'$. The triangle inequality gives (a).
(b) If $d(\bar X_i^{(t-2^j)},\bar X_i^{(t)})\ge\epsilon'$, then
$d(X_i^{(t-2^j)},X_i^{(t)})\ge\epsilon'-2\epsilon_x\ge\epsilon'/2$. By the triangle inequality in
each block and Minkowski's inequality across blocks,
$\bigl(\sum_id(X_i^{(t-2^j)},X_i^{(t)})^2\bigr)^{1/2}\le2^j\zeta$. So at most
$4\cdot4^j\zeta^2/\epsilon'^2$ blocks qualify for window $j$. Summing over $j\le\nu(t)$ gives (b).
(c) $d(\widehat Y_i^{(t-1)},\bar X_i^{(t)})\le d(\widehat Y_i^{(t-1)},\bar X_i^{(t-1)})+d(\bar
X_i^{(t-1)},\bar X_i^{(t)})\le\theta+(2\epsilon_x+\zeta)$. Hence $D_t\le\sqrt{|K_t|}\,
(\theta+\zeta+2\epsilon_x)$. Finally, $\sum_{t\le T}2^{\nu(t)}\le\sum_{j=0}^{\log_2T}(T/2^j)2^j
=T(\log_2T+1)$, and $\sqrt{16/3}<2.31$.
\end{proof}

The sets $K_t$ can be computed explicitly. A block can be in $K_t$ only if $\bar X_i$ changed
during one of the windows. For each level $j$, store the value of $\bar X_i$ at the start of the
current level-$j$ window the first time $\bar X_i$ changes in that window. This costs
$O(\log T)$ storage updates and $O(\log T)$ eigenvalue computations ($\Ot(\tau^\omega)$ each) per
change of $\bar X$.

\subsection{Amortized low-rank maintenance against a jumping target}

Let $Y^{(0)},\dots,Y^{(T)}\in\Sym^{n'}_{++}$ be block diagonal with a fixed block partition. We
maintain $\widetilde X^{(t)}$ by the update rule of Huang et al.~\cite[Algorithm~4]{HJSTZ22}
(``LowRankSlackUpdate'') with target $Y^{(t)}$ in place of their slack matrix and
$\log n'$ in place of $\log n$. Let $Z^{\mathrm{mid}}=Y^{(t+1)-1/2}\widetilde X^{(t)}Y^{(t+1)-1/2}-I$,
with eigenvalues $\lambda$ sorted so that $|\lambda_{\pi(1)}|\ge|\lambda_{\pi(2)}|\ge\cdots$. If
$|\lambda_{\pi(1)}|\le\epsilon_S$, the rule makes no change. Otherwise it takes the smallest
$r\le n'/2$ with $|\lambda_{\pi(2r)}|\le\epsilon_S$ and
$|\lambda_{\pi(2r)}|\le(1-1/\log n')|\lambda_{\pi(r)}|$ (or $r=n'/2$ if there is none). It then
sets the $2r$ largest eigenvalues of $Z^{\mathrm{mid}}$ to zero by a change of $\widetilde X$
of rank $r_t:=2r$, as in~\cite{HJSTZ22}. Since $Z^{\mathrm{mid}}$ is block diagonal, we may take its
eigenvectors blockwise, so the change is block diagonal. Its rank in block $j$ is denoted
$\rho_{t,j}$, with $\sum_j\rho_{t,j}=r_t$.

\begin{lemma}[Amortization with jumps]\label{lem:amortize}
Assume $\|Y^{(t)-1/2}Y^{(t+1)}Y^{(t)-1/2}-I\|_{\mathrm{op}}\le0.02$ for all $t$, let
$D_t:=\|Y^{(t)-1/2}Y^{(t+1)}Y^{(t)-1/2}-I\|_F$, and let $\epsilon_S\le0.01$ and
$\widetilde X^{(0)}=Y^{(0)}$. Then for all $t$,
$\|Y^{(t)-1/2}\widetilde X^{(t)}Y^{(t)-1/2}-I\|_{\mathrm{op}}\le\epsilon_S$, and for every
non-increasing $g\in\R^{n'}_{\ge0}$,
\[
\sum_{t}r_t\,g_{r_t}\;\le\;O\Bigl(\frac{\log n'}{\epsilon_S}\Bigr)\;\|g\|_2\sum_tD_t .
\]
\end{lemma}
\begin{proof}
Write $Z=Y^{(t)-1/2}\widetilde X^{(t)}Y^{(t)-1/2}-I$ and $Z^{\mathrm{new}}$ for the same matrix at
time $t+1$, and let $\Phi_g(Z)=\sum_ig_i|\lambda(Z)|_{[i]}$ with $|\lambda|_{[i]}$ the $i$-th largest
absolute eigenvalue. After an update, every eigenvalue that the rule keeps has absolute value at
most $|\lambda_{\pi(2r)}|\le\epsilon_S$. This gives the invariant
$\|Z\|_{\mathrm{op}}\le\epsilon_S$.

\emph{Decrease.} \cite[Lemma~10.11]{HJSTZ22} shows
$\Phi_g(Z^{\mathrm{mid}})-\Phi_g(Z^{\mathrm{new}})\ge\frac{\epsilon_S}{10\log n'}\,r_tg_{r_t}$. Its proof
uses only the update rule, so it applies verbatim. (The proof uses
$(1-1/\log n')^{\log n'}\ge1/e$, which holds only asymptotically. For small $n'$ the constant
$10$ must be enlarged, to about $27$ at $n'=8$. This affects only constants.)

\emph{Increase.} This step replaces \cite[Lemmas~10.9--10.10]{HJSTZ22}, which assume a Frobenius
step of at most $0.02$. Let $F=Y^{(t+1)-1/2}Y^{(t)1/2}$, so $Z^{\mathrm{mid}}=FZF^\top+(FF^\top-I)$.
The eigenvalues of $FF^\top$ are $1/\nu_i$, where $\nu_i$ are the eigenvalues of
$Y^{(t)-1/2}Y^{(t+1)}Y^{(t)-1/2}$. Since $|\nu_i-1|\le0.02$, we get
$\|FF^\top-I\|_F\le D_t/0.98$. Let $F=U\Sigma V^\top$ be an SVD and $Z'=V^\top ZV$. Then
$FZF^\top$ and $\Sigma Z'\Sigma$ have the same spectrum, $Z'$ and $Z$ have the same spectrum, and
$\|\Sigma Z'\Sigma-Z'\|_F\le\|\Sigma-I\|_F\|Z\|_{\mathrm{op}}(\|\Sigma\|_{\mathrm{op}}+1)\le
0.021\,D_t$, using $\|\Sigma-I\|_F\le\|\Sigma^2-I\|_F=\|FF^\top-I\|_F$. By the Hoffman--Wielandt
inequality, applied twice, the vectors of eigenvalues of $Z$ and $Z^{\mathrm{mid}}$, each sorted
in decreasing order, are at $\ell_2$-distance at most $1.05\,D_t$. The map $x\mapsto$ (absolute
values of $x$ sorted in decreasing order) is $1$-Lipschitz in $\ell_2$. With Cauchy--Schwarz this gives
$\Phi_g(Z^{\mathrm{mid}})-\Phi_g(Z)\le1.05\,\|g\|_2D_t$.

\emph{Summation.} $\Phi_g\ge0$ always and $\Phi_g=0$ at $t=0$. Summing the increase and
decrease bounds over $t$ gives the claim.
\end{proof}

The rule needs the eigenvalues of $Z^{\mathrm{mid}}$, block by block, and a global sorted order.
Keep the eigendecomposition of every block of $Y^{-1/2}\widetilde XY^{-1/2}-I$, and keep all
$n'$ eigenvalues in a balanced search tree keyed by absolute value. A block's decomposition
changes only when $Y$ or $\widetilde X$ changes in that block. Recomputing it costs
$\Ot(\tau^\omega)$, and one iteration of the rule costs $O((r_t+1)\log n')$.

\subsection{Low-rank updates of the Newton matrix and of its factorization}

Use the conversion of \cref{lem:params}: blocks $X_j\in\Sym^{J_j}$ with $|J_j|\le3\tau$,
$\nb=O(n/\tau)$ blocks, and the block elimination tree of \cref{lem:dualtd}, with height
$h=O(\log n)$ and node blocks of $b=O(\tau^2)$ rows. Write $A_j$ for the columns of $A$ that
belong to $X_j$ (in symmetric vectorization). The Newton matrix is
$M=\sum_jA_j(\widetilde X_j\otimes_s\widetilde X_j)A_j^\top$, where $\otimes_s$ is the symmetrized
Kronecker product.

\begin{lemma}[Rank of a block change]\label{lem:kron}
If $\widetilde X_j'-\widetilde X_j$ has rank $\rho$, then $M'-M=Y\,C\,Y^\top$ with
$Y\in\R^{m_{\mathrm{lp}}\times k}$, $C\in\Sym^k$, and $k\le2\rho|J_j|+2$. The term $+2$ accounts
for the rank-one part of $\widetilde H_j^{-1}$. A change of $\bar X_j$ alone changes $M$ by rank
at most~$2$. The rows of $Y$ are
supported on the rows of $A_j$, which lie in $O(1)$ nodes of the elimination tree. Computing
$Y$ and $C$ takes $O(T_{\mathrm{mat}}(\tau^2,\tau^2,\rho\tau))$ time.
\end{lemma}
\begin{proof}
Let $\Delta=\widetilde X_j'-\widetilde X_j=U\Lambda U^\top$ with $U\in\R^{|J_j|\times\rho}$. Then
$\widetilde X_j'\otimes\widetilde X_j'-\widetilde X_j\otimes\widetilde X_j=\Delta\otimes\widetilde X_j'+\widetilde X_j\otimes\Delta$,
whose range lies in $\mathrm{range}(U\otimes I)+\mathrm{range}(I\otimes U)$, of dimension
$\le2\rho|J_j|$. The same holds after symmetrization. Let $Q$ be an orthonormal basis of this
subspace, and set $Y=A_jQ$ and $C=Q^\top(\widetilde X_j'\otimes_s\widetilde X_j'-\widetilde X_j\otimes_s\widetilde X_j)Q$.
The rows of $A_j$ are the constraints of bag $j$ and the overlap constraints on its at most $3$
tree edges. By \cref{lem:dualtd} these lie in the node blocks of $j$ and of its neighbours. The
products cost $T_{\mathrm{mat}}(O(\tau^2),O(\tau^2),O(\rho\tau))$. The rank-one parts, old
and new, add two columns $A_jv_j$ to $Y$.
\end{proof}

We maintain a block $LDL^\top$ factorization $M=LDL^\top$. Here $L$ is unit block lower
triangular in the elimination order, with $L_{a,v}\ne0$ only if $a$ is an ancestor of $v$, and
$D=\mathrm{diag}(D_v)$. We also store $D_v^{-1}$, a square-root factor $G_v$ with
$G_vG_v^\top=D_v$, and $G_v^{-1}$. The product $LG$, with $G=\mathrm{diag}(G_v)$, is a
block-triangular factor of $M$ with the sparsity of a Cholesky factor. It can be used wherever
\GS{} use their Cholesky factor.

\begin{lemma}[Path-local update]\label{lem:pathupdate}
Let $M'=M+YCY^\top\succ0$, where the nonzero rows of $Y\in\R^{m_{\mathrm{lp}}\times k}$ lie in the
nodes of a set $S$. Let $\mathcal P$ be the set of nodes on the root paths of $S$. Then the
factorization of $M'$ differs from that of $M$ only in the block columns $L_{\cdot,v}$, and in
$D_v,D_v^{-1},G_v,G_v^{\pm1}$, for $v\in\mathcal P$. It can be computed in
$O\bigl(|\mathcal P|\,(h\,T_{\mathrm{mat}}(b,b,k)+k^\omega)\bigr)$ time when $k\le b$.
\end{lemma}
\begin{proof}
Process the nodes in elimination order, carrying a pair $(Y,C)$ with $Y$ initialized to the given
matrix. The invariant is: the Schur complement of $M'$ on the nodes not yet processed equals the
Schur complement of $M$ on those nodes plus $Y_{\mathrm{rest}}CY_{\mathrm{rest}}^\top$. At node
$v$, write $D=D_v$ and $B=L_{\mathrm{rest},v}D$ (the off-diagonal block of the current Schur
complement of $M$), and let $D'=D+Y_vCY_v^\top$. A direct expansion gives
\[
(E+Y_rCY_r^\top)-(B+Y_rCY_v^\top)D'^{-1}(B+Y_rCY_v^\top)^\top
=(E-BD^{-1}B^\top)+\widehat YC'\widehat Y^\top,
\]
with $\widehat Y=Y_r-L_{r,v}Y_v$ and $C'=C-CY_v^\top D'^{-1}Y_vC$. The new column is
$L'_{r,v}=L_{r,v}+\widehat YC(D'^{-1}Y_v)^\top$. Here $r$ denotes the unprocessed rows and $E$
the Schur complement of $M$ on them. If $Y_v=0$, nothing at $v$ changes and $(Y,C)$ is carried
unchanged. Otherwise the rows of $\widehat Y$ grow only by the ancestors of $v$, because
$L_{r,v}$ is supported there. By induction only nodes in $\mathcal P$ have $Y_v\ne0$. At
$v\in\mathcal P$:
\begin{itemize}
\item $D'^{-1}=D^{-1}-D^{-1}Y_v(I+CY_v^\top D^{-1}Y_v)^{-1}CY_v^\top D^{-1}$, and the $k\times k$
inverse exists because $D'$ is nonsingular.
\item $G_v'=G_v(I+Q\Gamma Q^\top)$, where $QR_w$ is a thin QR factorization of $G_v^{-1}Y_v$ and
$I+\Gamma$ is the Cholesky factor of $I+R_wCR_w^\top\succ0$.
\item $G_v'^{-1}=(I+Q((I+\Gamma)^{-1}-I)Q^\top)G_v^{-1}$.
\end{itemize}
Each costs $O(T_{\mathrm{mat}}(b,b,k)+k^\omega)$. Forming $L_{r,v}Y_v$ and $L'_{r,v}$ involves at
most $h$ ancestor blocks and costs $O(h\,T_{\mathrm{mat}}(b,b,k))$.
\end{proof}

\Cref{lem:pathupdate} is a block version of the multiple-rank update of Davis and
Hager~\cite{DH99}. We checked it numerically against refactorization (\cref{sec:lr-experiments}).
With $b=O(\tau^2)$, $k\le6\rho\tau$ and $|\mathcal P|=O(h)$, a rank-$\rho$ change in one block
costs
\begin{equation}\label{eq:Crho}
C(\rho):=\Ot\bigl(T_{\mathrm{mat}}(\tau^2,\tau^2,\rho\tau)\bigr)
=\Ot\bigl(\tau^{2\omega(1,1,\kappa_\rho)}\bigr),\qquad \kappa_\rho:=\tfrac12\bigl(1+\log_\tau\rho\bigr)\in[\tfrac12,1+o(1)].
\end{equation}
(Here $C(\rho)$ is the cost function; it is unrelated to the matrix $C$ in \cref{lem:pathupdate}.)
If $k>b$ at some node, split the update into pieces of rank $b$. This changes the bound only by a
constant factor.

\subsection{Cost accounting}

We use two facts about $\omega(1,1,\kappa)$. It is convex in $\kappa$ (tensor an
$\langle N^\lambda,N^\lambda,N^{\lambda a}\rangle$ algorithm with an
$\langle N^{1-\lambda},N^{1-\lambda},N^{(1-\lambda)b}\rangle$ algorithm). It also satisfies
$\omega(1,1,\kappa')\le\omega(1,1,\kappa)+(\kappa'-\kappa)$ for $\kappa'\ge\kappa$ (split the wide
factor). The second fact makes $C(\rho)/\rho$ non-increasing in $\rho$.

\begin{lemma}[Accounting]\label{lem:accounting}
Let $r_t=\sum_j\rho_{t,j}$ with $\rho_{t,j}\le3\tau$ and at most $\nb$ nonzero terms. Then
$\sum_jC(\rho_{t,j})\le2r_tg_{r_t}$, where $g_r:=C(1)$ for $r\le\nb$ and
$g_r:=C(r/\nb)\,\nb/r$ for $r>\nb$. This $g$ is non-increasing, and
\[
\|g\|_2=\Ot\Bigl(\sqrt{\nb}\,\bigl(\tau^{2\omega(1,1,1/2)}+\tau^{2\omega-1/2}\bigr)\Bigr).
\]
\end{lemma}
\begin{proof}
If $r_t\le\nb$, then $C(\rho)\le\rho\,C(1)$, which gives the claim. If $r_t>\nb$, the blocks with
$\rho_{t,j}\le r_t/\nb$ contribute at most $\nb\,C(r_t/\nb)=r_tg_{r_t}$ by monotonicity. The other
blocks contribute at most $\sum\rho_{t,j}C(r_t/\nb)/(r_t/\nb)\le r_tg_{r_t}$, because $C(\rho)/\rho$ is
non-increasing. For the norm, $\|g\|_2^2=\nb\,C(1)^2+\sum_{r>\nb}(\nb\,C(r/\nb)/r)^2$. The
terms are non-increasing, so the sum is at most
$\nb\int_1^{3\tau}(C(\rho)/\rho)^2\,d\rho$. Substitute $\rho=\tau^{2\kappa-1}$. The integrand
becomes $\tau^{o(1)}\cdot\tau^{e(\kappa)}d\kappa$ with
$e(\kappa)=4\omega(1,1,\kappa)-2\kappa+1$, which is convex. So $e(\kappa)\le\max(e(\tfrac12),e(1))=
\max(4\omega(1,1,\frac12),\,4\omega-1)$.
\end{proof}

\begin{proposition}[Re-instrumented central path maintenance]\label{prop:plumbing}
Run the CentralPathMaintenance data structure of \GS{} on the conversion of \cref{lem:params},
with two changes. First, the multiscale representation
$x=\hat x+\widetilde H^{-1/2}\beta_xc_x-\widetilde H^{-1/2}W^\top(\beta_xh+\epsilon_x)$ uses
$\widetilde H=\nabla^2\phi(\widetilde x)$ and $W=(LG)^{-1}A\widetilde H^{-1/2}$ in place of
$H_{\bar x}$ and $L_{\bar x}^{-1}AH_{\bar x}^{-1/2}$. Here $\widetilde X$ is maintained by
\cref{lem:amortize} against the target $\widehat Y$ of \cref{lem:dyadic}, and $(L,D,G)$ by
\cref{lem:pathupdate}. Second, every operation with a block of $H_{\bar x}^{\pm1/2}$ or
$\widetilde H^{\pm1/2}$ uses the Kronecker form $X^{\mp1/2}\otimes_sX^{\mp1/2}$. Third, detection
keeps \GS's norms. ApproxDS still sketches $H_{\bar x}^{1/2}x$ and $H_{\bar x}^{-1/2}s$, so
Theorems~4.18 and~4.21 of \GS{} apply unchanged. Using the $\widetilde H$-norm here would bring back the
issue of their Remark~4.19, since that norm changes inside dyadic windows. The
BlockBalancedSketch invariant $J_v=\Phi_{\chi(v)}H^{-1/2}A^\top$ relies on
$H_{\bar x}^{1/2}H_{\bar x}^{-1/2}=I$, which no longer holds. We therefore keep two instances,
with right factors $H_{\bar x}^{1/2}\widetilde H^{-1}A^\top$ on the $x$ side and
$H_{\bar x}^{-1/2}A^\top$ on the $s$ side. Here
$H_{\bar x}^{1/2}\widetilde H^{-1}=(\bar X^{-1/2}\widetilde X)\otimes_s(\bar X^{-1/2}\widetilde X)$ keeps
the Kronecker form. Both instances are updated at $\bar x$-events and at $\widetilde X$-events. The
$c_x$ term of $H_{\bar x}^{1/2}x$ becomes $\beta_xH_{\bar x}^{1/2}\widetilde H^{-1/2}c_x$. Its
BlockVectorSketch is updated locally, in $\Ot(\tau^\omega)$, at $\bar x$-, $\widetilde X$- and
$c_x$-events. Applications of $\widetilde H^{\pm1}$ use the Kronecker form and one
Sherman--Morrison correction. The costs are as follows:
\begin{itemize}
\item initialization: $\Ot(n\tau^{2\omega-1})$;
\item a restart (re-initialization of ExactDS and ApproxDS, keeping $\widetilde X$ and $(L,D,G)$):
$\Ot(n\tau^3)$;
\item one block update of $\bar x$: $\Ot(\tau^4)$. This includes both sketch instances and
the rank-$2$ path update for the rank-one part of $\widetilde H_j$ (\cref{lem:kron,lem:pathupdate}).
\item a rank-$\rho$ update of $\widetilde X_j$: $\Ot(C(\rho))$ plus $\Ot(\tau^4)$ to re-express the
representation and the sketches along the affected root paths;
\item Move: $O(1)$.
\end{itemize}
\end{proposition}
\begin{proof}[Argument]
The representation is changed exactly as \GS's ExactDS.Update changes it when one block of
$\bar x$ changes. The vectors $h,\epsilon_x,\epsilon_s$ are re-expressed so that $x$ and $s$
stay fixed. Because $L$ changes only on $\mathcal P$ (\cref{lem:pathupdate}), this touches only
the entries of $h$ and $\epsilon$ on $\mathcal P$. Recomputing them needs $(LG)^{-\top}$ applied
on a root path, which costs $\Ot(\tau^4)$. A block update of $\bar x$ no longer changes $L$. It
changes $\delta_\mu$, $c_x$, $h$ and the sketch weights of one block. Each of these is a product
of an $O(\tau^2)\times O(\tau^2)$ matrix ($A_j$ or a stored block of $L$) with $O(r)=\Ot(1)$
vectors along one root path, which costs $\Ot(\tau^4)$. The costs $T_{\mathrm{mat}}(n_{\max})$
and $T_{\Delta L,\max}$ that dominate $\mathsf B$ in \cref{thm:framework} no longer occur
there. Restart costs are \GS's $\mathsf A$ without $T_L$, with $T_H,T_n=O(\nb\tau^\omega)$ by the
Kronecker form. The remaining terms are $T_Z+\mathrm{nnz}(A)+\eta m_{\mathrm{lp}}m_{\max}=\Ot(n\tau^3)$
and the sketch initialization $\Ot(r\nb\tau^4)$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:lowrank}}{Theorem 6.1}}

\emph{Phases, weights, iterations.} We use \GS's common weight $w=\nu_{\max}=O(\tau)$ for all
blocks. This keeps their restart threshold $\epsilon_t=\bar\epsilon\min\{1,w/\nu_{\max}\}=\bar\epsilon$,
so only $\Ot(1)$ restarts are forced by changes of $\bar t$. We initialize with matrix slacks
(\cref{lem:init}), so both centering phases run on programs with $O(\nb)$ PSD blocks of size
$O(\tau)$ and weight $w$. The phase-$1$ Newton matrix is
$\sum_jA_j\bigl(\sum_{k=1}^3\widetilde X^{(k)}_j\otimes_s\widetilde X^{(k)}_j\bigr)A_j^\top$, and its
three families are maintained by \cref{lem:amortize} as one family of $3\nb$ blocks. At the
switch between the phases, $\widetilde X$ and $(L,D,G)$ are rebuilt once, at cost
$\Ot(n\tau^{2\omega-1})$. The barrier parameter is $\kappa=O(wn')=O(n\tau)$ in each phase, so
each phase runs $T=\Ot(\sqrt{n\tau})$ iterations \GS[Thm.~A.1]. Set $\epsilon_S=\bar\epsilon/24$, $\epsilon'=\bar\epsilon/(96\lceil\log_2(T+1)\rceil)$,
and run ApproxDS with local-norm tolerance $\epsilon'/8$ instead of $\bar\epsilon$, so that
$\epsilon_x\le\epsilon'/4$ in the metric $d$. Tightening this
tolerance by a polylogarithmic factor changes the counts of \GS{} only by polylogarithmic factors.
Then $\widetilde X\approx_{\epsilon_S}\widehat Y$ (\cref{lem:amortize}) and
$\widehat Y\approx_\theta\bar X$ (\cref{lem:dyadic}), with $\epsilon_S+\theta\le\bar\epsilon/12$.
So \cref{lem:decouple} applies with $c\le\bar\epsilon/6$, and the robust IPM analysis of \GS{} is
unchanged. By \GS's Lemma~A.4,
$(\sum_iw\|\delta_{x,i}\|_{x_i}^2)^{1/2}\le\frac98\alpha$. So the unweighted step satisfies
$\zeta\le\frac94\alpha/\sqrt w$. The per-block op-norm jump of $\widehat Y$ is
at most $\theta+\zeta+2\epsilon_x\le2.3\bar\epsilon\le0.02$, so \cref{lem:amortize} applies.
For this, take $\lambda\ge\max(\lambda_{\GS},120)$ in \GS's Algorithm~20, so that
$\bar\epsilon=1/\lambda\le1/120$. Since $\alpha=\bar\epsilon$ there,
$\zeta/\epsilon'\le216\lceil\log_2(T+1)\rceil/\sqrt w$, and \cref{lem:dyadic}(c) gives
$\sum_tD_t=O(\bar\epsilon\,T\log^2T/\sqrt w)=\Ot(\sqrt{n\tau}/\sqrt\tau)=\Ot(\sqrt n)$. (The $D_t$ of
\cref{lem:amortize} is measured by $\|e^{L}-I\|_F$ rather than $\|L\|_F$; for
$\|L\|_{\mathrm{op}}\le0.02$ the two differ by a factor of at most $1.03$.)

\emph{Hessian maintenance.} By \cref{lem:amortize,lem:accounting},
\begin{align*}
\sum_t\sum_jC(\rho_{t,j})&\le2\sum_tr_tg_{r_t}=\Ot\Bigl(\|g\|_2\sum_tD_t\Bigr)
=\Ot\Bigl(\sqrt{n/\tau}\,\bigl(\tau^{2\omega(1,1,1/2)}+\tau^{2\omega-1/2}\bigr)\sqrt n\Bigr)\\
&=\Ot\bigl(n\tau^{2\omega(1,1,1/2)-1/2}+n\tau^{2\omega-1}\bigr).
\end{align*}
Each block touched by a low-rank update also pays $\Ot(\tau^4+\tau^\omega)$ for the
representation and the eigendecompositions. This is at most $C(1)$ and is already counted.

\emph{The $\bar x$ part.} With weight $w$, the ApproxDS analysis of \GS{} with restart period
$q$ gives $\Ot(\epsilon_{\mathrm{apx}}^{-2}\zeta_x^2q^2)=\Ot(q^2/w)$ block updates of $\bar x$ per
$q$ iterations ($\zeta_x=2\alpha w^{-1/2}$, their Table~4). It also gives
$\Ot(T/q+1/\epsilon_t)=\Ot(T/q)$ restarts. With \cref{prop:plumbing}, the cost is
$\Ot\bigl((T/q)\,n\tau^3+Tq\,\tau^4/w\bigr)$. Choosing $q=\sqrt n$ gives
$\Ot(T\sqrt{n\tau^3\cdot\tau^4/\tau})=\Ot(n\tau^{3.5})$. Every change of $\bar x$ also pays $\Ot(\tau^\omega)$ for
\cref{lem:dyadic} and the eigendecompositions, which is less than $\tau^4$.

\emph{Total.} Add the initialization and phase-switch costs $\Ot(n\tau^{2\omega-1})$, the cost
of computing $X^c$ and $X^\circ$ in \cref{lem:init} (blockwise Newton steps plus one solve with
$AA^\top$, $\Ot(n\tau^{2\omega-1})$), and the output cost of
\cref{thm:main}. With $\omega=9/4$ and $\omega(1,1,\frac12)=2$, all three exponents are
$3.5$.
\qed

\begin{remark}[What is and is not new]
Observation (i) is the main new point. \GS{} tie the Newton matrix to $\bar x$, so they must
refactor whenever a block of $\bar x$ is refreshed. Once the two are decoupled, the low-rank
machinery of~\cite{JKLPS20,HJSTZ22} applies, provided its target is synchronized
(\cref{lem:dyadic}). Without the synchronization, the target $\bar X$ can jump in
$\Theta(\sqrt{\nb})$ blocks per iteration in a staggered pattern. Then $\sum_tD_t$ can be as large
as $T\nb^{1/4}$, and the bound degrades by that factor. The block-level amortization in
\cref{lem:accounting} needs no batching \emph{across} blocks. A rank-one change in one block is
already a rank-$\Theta(\tau)$ product, $T_{\mathrm{mat}}(\tau^2,\tau^2,\tau)$, which fast
rectangular multiplication handles in $\tau^{4+o(1)}$ time. This rectangular product, and not
batching, is what makes low-rank refreshes pay off.
\end{remark}

\begin{remark}[Inequalities, decomposable SDPs]
We expect the same argument to apply to the setting of \cref{thm:decomp}, with $\tau^2$ replaced
by $\tau^2+\gamma'$ in the node size. Inequality constraints are different. A refresh of one
scalar slack is a rank-one change of the Newton matrix inside a node block of size
$\Theta(\tau^2)$, and \cref{lem:pathupdate} charges $\Theta(\tau^4)$ for it. Slack blocks of the
weight used here are not refreshed less often, so the accounting of this section does not carry
over directly. We state neither variant formally.
\end{remark}

\section{How far can the exponent go?}\label{sec:limits}

\paragraph{Sanity check 1: no structure ($\tau=n$).}
With a single bag, \eqref{eq:sdp} is a dense SDP with up to $m=\Theta(n^2)$ constraints (by
\cref{lem:mbound}, $m\le n\tau$). The robust log-barrier IPM of Jiang et al.~\cite{JKLPS20}
solves it in $\Ot(\sqrt n(mn^2+m^\omega+n^\omega))=\Ot(n^{2\omega+1/2})$. \Cref{thm:main} at
$\tau=n$ gives exactly $n^{2\omega+1/2}$. The bound of \GS{} gives $n^{2\omega+3/2}$, a factor
$n$ \emph{worse than ignoring the structure}.

\paragraph{Sanity check 2: never worse than dense in the worst case.}
The class of SDPs with parameters $(n,\tau)$ contains instances with $m=n\tau$ constraints
(\cref{lem:mbound} is tight up to constants). On such instances the bound of~\cite{JKLPS20} is
at least $\sqrt n\,(n\tau)^\omega$.
\begin{proposition}\label{prop:monotone}
For all $1\le\tau\le n$, $n\tau^{2\omega-1/2}\le\sqrt n\,(n\tau)^\omega$. Hence the worst-case
bound of \cref{thm:main} over the class never exceeds the worst-case bound of~\cite{JKLPS20}
over the same class.
\end{proposition}
\begin{proof}
The inequality is equivalent to $\tau^{\omega-1/2}\le n^{\omega-1/2}$.
\end{proof}
The comparison is only worst-case. On instances with few constraints, such as MaxCut with
$m=n$, a dense solver costs $\Ot(n^{\omega+1/2})$, which beats \cref{thm:main} when $\tau$ is close
to $n$. Our method pays for the $\Theta(n\tau)$ overlap constraints whatever $m$ is. \Cref{prop:mbarrier} and \cref{sec:fewcons} show what can and cannot be saved when $m$
is small.

By contrast, $n\tau^{2\omega+1/2}\le\sqrt n(n\tau)^\omega$ holds only when
$\tau\le n^{(\omega-1/2)/(\omega+1/2)}$, that is, $\tau\le n^{7/11}\approx n^{0.64}$ for $\omega=9/4$. Above this threshold the \GS{} bound is
worse than the generic one.

\paragraph{A block-diagonal benchmark.}
Take $\nb=n/\tau$ disjoint dense blocks, each of dimension $\tau$ with $\Theta(\tau^2)$
constraints. These SDPs belong to our class, and they can be solved block by block with the
algorithm of Huang et al.~\cite{HJSTZ22}, in time
$\nb\cdot\Ot(\tau^{2\omega}+\tau^{4.5})=\Ot(n\tau^{2\omega-1}+n\tau^{3.5})$. Beating
$n\tau^{2\omega-1}$ on these inputs would improve the best known dense bound for
$m=\Theta(n^2)$. \Cref{thm:main} exceeds the benchmark by exactly $\sqrt\tau$. This is the gap
between the dense bounds of~\cite{JKLPS20} ($\sqrt n\cdot m^\omega$) and~\cite{HJSTZ22}
($m^\omega$) when $m=\Theta(n^2)$; with one block, \cref{thm:main} reproduces the former.
\Cref{thm:lowrank} matches the benchmark: with $\omega(1,1,\frac12)=2$ its middle term is also
$n\tau^{3.5}$, and with $\omega=9/4$ all terms are $n\tau^{3.5}$. With one block it gives
$n^{4.5}$, the bound $m^\omega+m^{2.25}$ of~\cite{HJSTZ22} at $m=n^2$.

\paragraph{Relation to the 2026 dense solvers of Song and Zhang.}
Song and Zhang recently gave two new dense SDP solvers. One uses a matrix Lee--Sidford barrier
with parameter $\Ot(m)$, giving $\Ot(n^\omega+n^2m^{3/2})$ for $m\le n$~\cite{SZ26a}. The other
uses sampled slack and gradient updates that undercut the input size $mn^2$ per iteration,
giving $n^{3.25+o(1)}$ for $m=\Theta(n)$ and the envelope of their Corollary~B.11 for general
$m$~\cite{SZ26}. We checked whether either can improve \cref{thm:lowrank}. For the class as
defined, the answer is no, unless dense SDPs become faster:

\begin{proposition}[Dense barrier]\label{prop:densebarrier}
Suppose an algorithm solves every SDP satisfying \cref{ass:main} in time $O(n\tau^{c})$ for some
$c<3.5$. Then it solves dense SDPs with $m=\Theta(n^2)$ linearly independent constraints in time
$O(n^{1+c})=o(n^{4.5})$ (take $\tau=n$). It also solves any batch of $n/\tau$ independent such
SDPs of dimension $\tau$ in amortized time $O(\tau^{1+c})=o(\tau^{4.5})$ each. The best bound
known for $m=\Theta(n^2)$ is $n^{4.5}$. This is attained by~\cite{HJSTZ22} and by
\cite[Theorem~1.3]{SZ26}, and not improved by any entry in column $b=2$ of
\cite[Table~2]{SZ26}. Since $\omega=9/4$, it also equals the cost $m^\omega$ of inverting a single
$m\times m$ Newton matrix.
\end{proposition}

So the new techniques do not help in the worst case. The reason is that our converted program
always has $\Theta(\tau^2)$ overlap constraints per bag. In terms of the dense solvers, each block
is therefore in the regime $m_b=\Theta(n_b^2)$, where $n^{4.5}$ is still the frontier. With
$\omega=9/4$, three independent bottlenecks coincide at $n\tau^{3.5}$:
\begin{itemize}
\item one exact factorization of the converted Newton matrix, $\nb\tau^{2\omega}$;
\item the rank-one Hessian updates, $\Ot(\sqrt n)\cdot\sqrt{\nb}\cdot T_{\mathrm{mat}}(\tau^2,\tau^2,\tau)$;
\item the input reading of the $\bar x$ part, $\Ot(T\sqrt{\mathrm{nnz}(A)\cdot\tau^4/w})$.
\end{itemize}
The sampling techniques of~\cite{SZ26} target the third bottleneck, which comes from reading the
input. The other two remain.

\paragraph{Few original constraints: the coupling is not free.}
The worst case needs $m=\Theta(n\tau)$ original constraints. For smaller $m$ one is tempted to
count independent blocks: $n/\tau$ blocks of dimension $\tau$ with $m\tau/n$ constraints each,
which gives $(n/\tau)\,T_{\mathrm{dense}}(\tau,m\tau/n)$ with the Song--Zhang envelope
$T_{\mathrm{dense}}$, or $n\tau^{2.25}$ for $m=\Theta(n)$. This count is too optimistic. Bags that share a separator constrain
one common dense block, and the following reduction shows that the right target is
$m\tau^{2\omega-2}$, even when the constraints can be charged evenly to the bags.

\begin{proposition}[Barrier for few constraints]\label{prop:mbarrier}
Fix $\beta\in[0,1]$. Let $\mathcal C_\beta$ be the class of SDPs that satisfy \cref{ass:main}, have
$O(n\tau^\beta)$ constraints, and whose constraints can be \emph{charged} to bags so that each
constraint is charged to one bag that contains its support and each bag is charged
$O(\tau^{1+\beta})$ constraints. Suppose an algorithm solves every instance of $\mathcal C_\beta$
in time $O(n\tau^c)$. Then it solves every dense SDP of dimension $d$ with $m_d=\Theta(d^2)$
linearly independent constraints (necessarily $m_d\le d(d+1)/2$) in time $O(d^{2-\beta+c})$. So
$c<2\omega-2+\beta$, that is, time $o(m\tau^{2\omega-2})$ on the instances with
$m=\Theta(n\tau^\beta)$, would solve these dense SDPs in $o(d^{2\omega})=o(d^{4.5})$ time. No entry
in column $b=2$ of \cite[Table~2]{SZ26} achieves this.
\end{proposition}
The hypothesis bounds the constraints \emph{charged} to a bag, not the constraints whose support
lies in it. For $\beta<1$ the second, stronger bound fails on the instances below: every dense
constraint is supported in every bag $K\cup P_i$.
\begin{proof}
Let the dense SDP have data $C,A_1,\dots,A_{m_d}\in\Sym^d$ and $b$, and let $k=\lceil
d^{1-\beta}\rceil$. Take the vertex set $K\cup P_1\cup\dots\cup P_k$ with $|K|=|P_i|=d$. Put the
dense data on $K\times K$. Add the constraint $X_{vv}=1$, with zero cost, for every
$v\in P:=P_1\cup\dots\cup P_k$. The SDP graph is a clique on $K$ plus isolated vertices. The bags
$B_i=K\cup P_i$, joined in a path, form a tree decomposition of it with $\tau=2d$. Since
$k\,d^{1+\beta}\ge d^2\ge m_d$, we can split the $m_d$ dense constraints into $k$ groups of at most
$\lceil d^{1+\beta}\rceil$. Charge group $i$ and the constraints of $P_i$ to $B_i$; each bag
contains the support of every constraint charged to it. Then $n=\Theta(d^{2-\beta})$,
$m=m_d+kd=\Theta(d^2)=\Theta(n\tau^\beta)$, and each bag is charged $O(\tau^{1+\beta})$
constraints. Every feasible $X$ restricts to a feasible
$X_{KK}$ with the same objective value. Every feasible $Z$ of the dense SDP extends to the feasible
matrix $Z\oplus I_P$. So the two SDPs have the same value, and restricting an $\epsilon$-approximate
solution to $K\times K$ gives an $\epsilon$-approximate solution of the dense SDP. The parameters
$R$ and $r$ of \cref{ass:main} change by $\mathrm{poly}(d)$ factors, which affects only the
logarithmic factor. The running time is $O(n\tau^c)=O(d^{2-\beta+c})$.
\end{proof}

For $\beta=1$ this is \cref{prop:densebarrier}. For $m=\Theta(n)$ (that is, $\beta=0$) the barrier
is $n\tau^{2\omega-2}=n\tau^{2.5}$, above the independent-block count $n\tau^{2.25}$. The gap
between \cref{thm:lowrank} and the barrier is $n\tau/m$. It is largest, a factor $\tau$, when
$m=\Theta(n)$.

\paragraph{MaxCut.}
The reduction does not apply to MaxCut, whose only constraints are $X_{vv}=1$. So the
independent-block count for MaxCut is not excluded. A dense log-barrier IPM costs
$\Ot(n_b^{\omega+1/2})$ per block, and the count is $n\tau^{\omega-1/2}=n\tau^{1.75}$. The same
argument on the whole matrix gives the hybrid bound $\Ot(\min\{n\tau^{3.5},\,n^{\omega+1/2}\})$
for MaxCut, which switches at $\tau=n^{1/2}$.

For an exact Newton step by dense elimination, however, the coupling costs as much as in
\cref{prop:mbarrier}. Take a
clique $K$ with $|K|=\tau$ and $\tau^2$ further vertices $P$, each adjacent to all of $K$ and to
nothing else. This graph has treewidth $\tau$ and $n=\tau^2+\tau$ vertices. Let $\widehat X$ be the
maximum-determinant completion (\cref{sec:fewcons}). For $p\ne q$ in $P$ we have
$\widehat X_{pq}=X_{pK}X_K^{-1}X_{Kq}$. So the MaxCut Newton matrix
$\widehat X\circ\widehat X$ (\cref{prop:newtonstep}), restricted to $P$, equals
$D+(F\odot F)(X_K\otimes X_K)(F\odot F)^\top$. Here $D\succeq0$ is diagonal,
$F=X_{PK}X_K^{-1}$, and $\odot$ is the row-wise Kronecker (Khatri--Rao) product. The second term
generically has rank $\tau(\tau+1)/2$; we checked this numerically (\cref{sec:sc-experiments}).
Solving with it amounts to a dense system of dimension $\tau(\tau+1)/2$ with a fourth-moment
matrix. With fast matrix multiplication this costs $\tau^{2\omega}=n\tau^{2\omega-2}$. So on this
instance a single Newton step, solved by this dense elimination, already costs what
\cref{prop:mbarrier} allows at $\beta=0$. A method that reaches $n\tau^{1.75}$ for MaxCut would have
to solve such systems in another way. This is not a lower bound: we do not know whether an
approximate solve, or a method of another kind, can avoid the cost.

\section{Few constraints: the sparse cone and two lazy schemes}\label{sec:fewcons}

The barrier of \cref{prop:mbarrier} is met by a single Newton step of the classical sparse-cone
method; the bottleneck lies elsewhere. This section treats SDPs whose constraints are
$X_{vv}=b_v$ (MaxCut, $\mathbb Z_2$ synchronization and other elliptope programs).

\subsection{A Newton step without overlap constraints}\label{sec:sc-newton}
 Let $E$ be the chordal pattern of the compressed
decomposition (\cref{lem:compress}), with cliques $\gamma_k$ and with separator $\alpha_e$ on each
tree edge $e$. A partial matrix $X\in\Sym_E$ has a positive definite completion if and only if
$X_{\gamma_k}\succ0$ for all $k$~\cite{GJSW84}. Its maximum-determinant completion $\widehat X$ has
$\widehat X^{-1}\in\Sym_E$, and
\begin{equation}\label{eq:cliqueformula}
\phi^*(X):=-\log\det\widehat X=\sum_k\bigl(-\log\det X_{\gamma_k}\bigr)+\sum_e\log\det X_{\alpha_e}
\end{equation}
\cite[Ch.~10]{VA15}. Up to an additive constant, $\phi^*$ is the conjugate of $-\log\det S$ on the
cone of positive definite matrices with pattern $E$. So it is an $n$-self-concordant barrier for
the cone of completable partial matrices. Its Hessian satisfies
$\nabla^2\phi^*(X)^{-1}[Y]=P_E(\widehat XY\widehat X)$, and gradients and Hessian products cost
$O(\nb\tau^\omega)$ by multifrontal recursions~\cite{ADV13,VA15}. A path-following method on this
cone works with $X\in\Sym_E$ directly. It has no copies of separator entries and no overlap
constraints.

\begin{lemma}[Two barriers]\label{lem:twobarriers}
On consistent copies $X_k=X_{\gamma_k}$, the barrier of the overlap conversion is
$\sum_k-\log\det X_{\gamma_k}=\phi^*(X)+\sum_e\bigl(-\log\det X_{\alpha_e}\bigr)$.
\end{lemma}
\begin{proof}
This follows from \eqref{eq:cliqueformula}.
\end{proof}

So the conversion equals the sparse-cone method plus one extra log-det barrier per separator. The
extra terms do not cancel, and this is what makes the separators expensive.

\begin{lemma}[Telescoping]\label{lem:telescope}
Let $T$ be the subtree of the clique tree below an edge $e$, with separator $\alpha=\alpha_e$. Let
$\Psi_T$ be the sum of the terms of \eqref{eq:cliqueformula} for the cliques of $T$ and for the edges
inside $T$, plus $\log\det X_\alpha$. Then the Schur complement of $\nabla^2\Psi_T$ onto the
entries $\alpha\times\alpha$ is zero. Suppose also that $T$ carries $m_T$ linear equality
constraints. Eliminate all other entries of $T$ and the multipliers from the KKT matrix of $T$.
The resulting Schur complement on the entries $\alpha\times\alpha$ has rank at most
$\min\{m_T,|\alpha|(|\alpha|+1)/2\}$.
\end{lemma}
\begin{proof}
By \eqref{eq:cliqueformula} applied to $T$, $\Psi_T=-\log\det\widehat X_T+\log\det X_\alpha$, where
$\widehat X_T$ is the maximum-determinant completion of the partial matrix of $T$. Let $H_T$ be the
Hessian of $-\log\det\widehat X_T$ with respect to the entries of $T$. Then
$H_T^{-1}[Y]=P_{E_T}(\widehat X_TY\widehat X_T)$. Its block on the entries $\alpha\times\alpha$
is $Y\mapsto X_\alpha YX_\alpha$, because $(\widehat X_T)_{\alpha\alpha}=X_\alpha$. The Schur complement of $H_T$ onto these
entries is the inverse of that block, $Y\mapsto X_\alpha^{-1}YX_\alpha^{-1}$. This is
$\nabla^2(-\log\det X_\alpha)$, which the term $\log\det X_\alpha$ cancels. For the second claim,
write the KKT matrix with private entries $p$, separator entries $s$ and constraint rows
$[A_p\ A_s]$. Block elimination of $p$ and of the multipliers gives
\[
(H_{ss}-H_{sp}H_{pp}^{-1}H_{ps})+W^\top G^{-1}W,\qquad W=A_s-A_pH_{pp}^{-1}H_{ps},\quad G=A_pH_{pp}^{-1}A_p^\top .
\]
The first term is zero, and $W$ has $m_T$ rows. ($H_{pp}\succ0$ because $\phi^*$ is strictly convex
on $\Sym_E$. If $G$ is singular, replace $G^{-1}$ by a pseudo-inverse on the range of $A_p$.)
\end{proof}

For the conversion, \cref{lem:twobarriers} adds $-\log\det X_\beta$ for every edge inside $T$. If
$T$ is one clique, the separator block is $X_\alpha^{-1}\otimes X_\alpha^{-1}$. For a path of two
cliques, a Woodbury computation gives $(X_\alpha\otimes X_\alpha-\tfrac12W\otimes W)^{-1}$ with
$W=X_{\alpha\alpha'}X_{\alpha'}^{-1}X_{\alpha'\alpha}$. Deeper or branching subtrees give sums of
such terms with different factors, for which no fast inverse is known
(\cref{sec:sc-experiments}). So with bags of size $\Theta(\tau)$, the clique-tree elimination of
the converted Newton matrix handles a dense $\Theta(\tau^2)$-dimensional block at every one of the
$\nb$ nodes. This is the $\nb\tau^{2\omega}=n\tau^{2\omega-1}$ term of \cref{thm:lowrank}, whatever
$m$ is. On the sparse cone the barrier passes nothing up the tree, and only the constraints do.
(When the constraints per bag grow only linearly with the bag size, as for MaxCut, coarser bags
also avoid this term; see \cref{prop:coarse}.)

\begin{proposition}[Sparse-cone Newton step]\label{prop:newtonstep}
Consider SDPs whose constraints are $X_{vv}=b_v$ for $v\in[n]$ (MaxCut, $\mathbb Z_2$
synchronization, and other elliptope programs), with a tree decomposition of width $\tau\le\sqrt n$.
Let $X$ be in the interior of the completable cone, with $\widehat X^{-1}$ given by its clique
factors. One exact Newton step of the path-following method with barrier $\phi^*$ costs
$\Ot(n\tau^{2\omega-2})$, which is $\Ot(n\tau^{2.5})$ with $\omega=9/4$. After the factorization,
each further solve with the same matrix costs $\Ot(n\tau^2)$.
\end{proposition}
\begin{proof}
\emph{Reduction.} With $A_v=e_ve_v^\top$, the normal matrix is
$M_{uv}=A_u\bullet(\widehat XA_v\widehat X)=\widehat X_{uv}^2$, that is,
$M=\widehat X\circ\widehat X\succ0$ (Schur product theorem). The right-hand side and the
back-substitution apply $\nabla^2\phi^*(X)^{-1}$ to a vector, at cost $O(\nb\tau^\omega)$.

\emph{Low rank across boundaries.} Let $U$ be the vertex set of a connected union of bags, and let
$\beta_U\subseteq U$ be the set of its vertices that also lie in bags outside it. Because
$\widehat X^{-1}\in\Sym_E$ and $\beta_U$ separates $U$ from the rest, we have
$\widehat X_{uv}=F_u\widehat X_{\beta_Uv}$ for $u\in U$ and $v\in V:=[n]\setminus U$, where
$F_U=\widehat X_{U\beta_U}\widehat X_{\beta_U\beta_U}^{-1}$ (rows $F_u$). Squaring entrywise gives
\[
M_{UV}=(F_U\odot F_U)(G_V\odot G_V)^\top,\qquad G_V:=\widehat X_{V\beta_U}.
\]
Both factors act through the space of symmetric $|\beta_U|\times|\beta_U|$ matrices, so $M_{UV}$
has rank at most $|\beta_U|(|\beta_U|+1)/2$. If $W\subseteq U$ is a cluster with boundary
$\beta_W$, then $\beta_U\cap W\subseteq\beta_W$, and the same separation argument gives
$F_U|_W=F_W\,\widehat X_{\beta_W\beta_U}\widehat X_{\beta_U\beta_U}^{-1}$. So the bases are nested,
and the transfer matrices are Kronecker squares of $\tau\times\tau$-sized matrices.

\emph{Hierarchy.} The compressed clique tree has $O(n/\tau)$ nodes of degree at most~$3$. Group it
into connected clusters of $\Theta(\tau)$ nodes, so of $\Theta(\tau^2)$ vertices each. Build a
balanced recursive decomposition of the cluster tree into connected clusters of depth $O(\log n)$,
each with $O(1)$ boundary edges (topology trees~\cite{Fre85}). Then $|\beta_U|=O(\tau)$ for every
cluster, and $M$ is a hierarchically semiseparable matrix with nested bases of rank
$r=O(\tau^2)$ and leaves of size $s=\Theta(\tau^2)$, where we take $s\ge2r$. The leaf blocks
$M_{UU}=\widehat X_{UU}\circ\widehat X_{UU}$ come from the maximum-determinant completion of the
leaf's own partial matrix, which equals $\widehat X_{UU}$~\cite[Ch.~10]{VA15}. Computing it as the
inverse of a sparse matrix costs $O(s^\omega)$. The transfer and coupling matrices are products
of $O(\log n)$ separator-to-separator blocks of $\widehat X$, computed along the tree in
$\Ot(n\tau^{\omega-1})$ total. The ULV factorization of~\cite{CGP06} processes each node with
$O(1)$ dense operations on matrices of order $O(r+s)$. With fast matrix multiplication this costs
$O((n/s)(s^\omega+r^\omega))=O(n\tau^{2\omega-2})$, and a solve costs $O(n(r+s))=O(n\tau^2)$.
\end{proof}

\begin{remark}[What is missing]\label{rem:missing}
\Cref{prop:newtonstep} is not a running-time bound. A short-step method with exact steps needs
$\Ot(\sqrt n)$ of them, which gives $n^{1.5}\tau^{2.5}$. This is superlinear in $n$ and never better
than \cref{thm:lowrank} when $\tau\le\sqrt n$. Linear-in-$n$ bounds come from the robust IPM with
lazily updated blocks~\cite{DLY21,GS22}. Its analysis needs a \emph{separable} barrier over a
product of cones. By \cref{lem:twobarriers}, a product of PSD blocks over the cliques brings back
the extra separator barriers. The terms $\psi_k=-\log\det X_{\gamma_k}+\log\det X_{\alpha_k}$ in
which \eqref{eq:cliqueformula} decomposes are convex, but they are not barriers for any block cone:
their total parameter is $n<\sum_k|\gamma_k|$. So a robust IPM needs blocks larger than cliques. The rest of this section gives such a design
and shows where it stops.
\end{remark}

\subsection{A robust IPM with coarse blocks}\label{sec:sc-coarse}
Separability holds if the blocks are clusters of cliques. Group the clique tree into connected
clusters $U$ and give each cluster its own copy of its partial matrix, with overlap rows only on
the separators between clusters. The completion barrier $\phi^*_U$ of the partial matrix of $U$ is
a $|V_U|$-self-concordant barrier for the cone of completable partial matrices with pattern $E_U$.
So the program is a product of cones, as \cref{thm:framework} requires. By \cref{lem:twobarriers}
applied to the cluster tree, the extra log-det barriers now sit only on the separators between
clusters. The simplest instance takes each cluster to be one dense bag: apply
\cref{lem:compress} with $s=\tau^2$. Every new bag is a union of old bags along a connected
subtree, so the separators between new bags are separators of the old decomposition and have
size at most~$\tau$.

\begin{proposition}[Coarse bags for elliptope SDPs]\label{prop:coarse}
Consider SDPs with constraints $X_{vv}=b_v$ ($v\in[n]$) and a tree decomposition of width~$\tau$
with $\tau^2\le n$. Run the centering framework of \GS{} on the conversion with
$\nb=O(n/\tau^2)$ bags of size $O(\tau^2)$, with the Newton matrix tied to $\bar x$ (no low-rank
maintenance). Implement every block operation in the Kronecker form of \cref{prop:plumbing}
(its second change). The running time is
\[
\Ot\bigl(n\,(\tau^{2\omega-1}+\tau^{\omega+1})\log\tfrac{R}{r\epsilon}\bigr)=\Ot\bigl(n\tau^{2\omega-1}\log\tfrac{R}{r\epsilon}\bigr)
\]
for every value of $\omega\ge2$. With $\omega=9/4$ this is $n\tau^{3.5}$, the bound of
\cref{thm:lowrank}, obtained without the decoupling, the low-rank updates or rectangular matrix
multiplication. Like \cref{prop:plumbing}, the Kronecker re-instrumentation is argued, not
re-proved.
\end{proposition}
\begin{proof}[Argument]
Each bag $j$ carries at most $|J_j|=O(\tau^2)$ diagonal constraints (each vertex is assigned to
one bag) and $O(\tau^2)$ overlap rows on its at most three tree edges. So \cref{lem:dualtd} gives a
block elimination tree with $\nb=O(n/\tau^2)$ nodes of size $m_{\max}=O(\tau^2)$ and depth
$O(\log n)$. The node blocks of $A(\bigoplus_jX_j\otimes_sX_j)A^\top$ have entries $X_{uv}^2$,
$X_{ui}X_{vj}$ and $X_{ik}X_{jl}$, so each node is formed in $O(\tau^4)$ time and factored in
$O(\tau^{2\omega})$. Every block Hessian operation is a Kronecker product of $O(\tau^2)$-sized
matrices, at cost $\Ot(\tau^{2\omega})$. This replaces the term $T_{\mathrm{mat}}(n_{\max})=\tau^{4\omega}$
that \cref{thm:framework} charges for a dense Hessian of a block with $n_{\max}=\Theta(\tau^4)$
variables. Hence, in the notation of \cref{thm:framework},
$\mathsf A=\Ot(\nb\tau^{2\omega}+\eta\,m_{\mathrm{lp}}m_{\max})=\Ot(n\tau^{2\omega-2}+n\tau^2)$,
since $m_{\mathrm{lp}}=O(n)$ and $\mathrm{nnz}(A)=O(n)$, and $\mathsf B=\Ot(\tau^{2\omega})$. Also
$\sqrt{\nb\nu_{\max}}=O(\sqrt n)$. The time is
$\Ot(\sqrt n\sqrt{\mathsf A\mathsf B})=\Ot(n\tau^{2\omega-1}+n\tau^{\omega+1})$. The initialization of
\cref{lem:init} carries over with bags of size $O(\tau^2)$.
\end{proof}

With $\Theta(\tau)$-sized bags, each block is refreshed about $\sqrt\tau$ times at cost
$\tau^{2\omega}$ (\cref{rem:reading}). With $\Theta(\tau^2)$-sized bags there are $\tau$ times fewer
blocks, each refreshed about $\tau$ times at the same cost. This works only because the
constraints of a bag grow linearly with its size. For general SDPs a bag of size $\tau^2$ can carry
$\Theta(\tau^4)$ constraints. One factorization of the coarse conversion costs
$\nb\tau^{2\omega}=n\tau^{2\omega-2}$, the same as \cref{prop:newtonstep}. So for the Newton step
alone, the sparse cone is not needed.

\subsection{Where two lazy schemes lose their gain}\label{sec:sc-lazy}
\Cref{sec:lowrank} replaced the refresh cost $\tau^{2\omega}$ by the cost $C(\rho)$ of a low-rank
update. For elliptope SDPs we examine two choices of block, and in neither does this work as it
stands.

\emph{Dense coarse blocks.} A rank-one change $X_j\to X_j+uu^\top$ changes the diagonal rows of
the node by $2\,\mathrm{Diag}(u)X_j\mathrm{Diag}(u)+(u\circ u)(u\circ u)^\top$. This change
generically has full rank $\Theta(\tau^2)$, so every refresh costs $\tau^{2\omega}$ again.

\emph{Sparse cluster blocks.} Here a rank-$\rho$ change inside one clique changes the Newton
matrix only by rank $O(\rho\tau)$, as in the proof of \cref{prop:newtonstep}. But the
approximation must now hold for the block Hessian $\nabla^2\phi^*_U$, and this is where the
completion barrier is weak. For clique $k$ with private vertices $\nu_k$ and separator $\alpha_k$,
write $D_k=X_{\nu_k}-X_{\nu_k\alpha_k}X_{\alpha_k}^{-1}X_{\alpha_k\nu_k}$ and
$B_k=X_{\nu_k\alpha_k}X_{\alpha_k}^{-1}$. These are the conditional covariance and the regression
of $\nu_k$ on $\alpha_k$. For the root clique, $D_k=X_{\gamma_k}$ and $B_k$ is empty.

\begin{lemma}[Conditional coordinates]\label{lem:fisher}
For $\Delta\in\Sym_E$, let $D_k'$ and $B_k'$ be the derivatives of $D_k$ and $B_k$ at $X$ in direction
$\Delta$. Then
\[
\nabla^2\phi^*(X)[\Delta,\Delta]=\sum_k\Bigl(\bigl\|D_k^{-1/2}D_k'D_k^{-1/2}\bigr\|_F^2
+2\bigl\|D_k^{-1/2}B_k'X_{\alpha_k}^{1/2}\bigr\|_F^2\Bigr).
\]
\end{lemma}
\begin{proof}
Since $\nabla^2\phi^*(X)^{-1}=P_E(\widehat X\,\cdot\,\widehat X)$, the quadratic form
$\nabla^2\phi^*(X)[\Delta,\Delta]$ is the minimum of
$\|\widehat X^{-1/2}\widetilde\Delta\widehat X^{-1/2}\|_F^2$ over the symmetric $\widetilde\Delta$ with
$P_E(\widetilde\Delta)=\Delta$. The minimizer satisfies
$\widehat X^{-1}\widetilde\Delta\widehat X^{-1}\in\Sym_E$. The derivative $\widehat X'$ of the
completion satisfies this too, because $\widehat X^{-1}\in\Sym_E$ along the path. So the minimum
is $\|\widehat X^{-1/2}\widehat X'\widehat X^{-1/2}\|_F^2$, which is twice the Fisher information of
$N(0,\widehat X)$ along the path. The inverse of $\widehat X$ has pattern $E$, so this Gaussian
factors along the clique tree into the conditionals $N(B_kx_{\alpha_k},D_k)$. By the chain rule,
the Fisher information is the sum of the conditional ones,
$\frac12\|D_k^{-1/2}D_k'D_k^{-1/2}\|_F^2+\mathbb E\|D_k^{-1/2}B_k'x_{\alpha_k}\|^2$, with
$\mathbb E\,x_{\alpha_k}x_{\alpha_k}^\top=X_{\alpha_k}$.
\end{proof}

So the local norm of a block is an $\ell_2$ sum over its cliques. Lazy maintenance, however,
controls each clique separately. The price is a factor $\sqrt N$.

\begin{lemma}[Robustness loss]\label{lem:robustloss}
Let $S=\sum_kG_k$ be the precision $\widehat X^{-1}$ of a subtree with $N$ non-root cliques, where
$G_k=[I;-B_k^\top]D_k^{-1}[I,-B_k]$ is embedded in $\gamma_k$. Build $\widetilde S$ in the same way
from $\widetilde D_k,\widetilde B_k$ with $e^{-\epsilon}D_k\preceq\widetilde D_k\preceq e^{\epsilon}D_k$ and
$\|D_k^{-1/2}(\widetilde B_k-B_k)X_{\alpha_k}^{1/2}\|_{\mathrm{op}}\le\epsilon_B$. If
$\epsilon_B\sqrt N\le1$, then
\[
e^{-\epsilon}(1-\epsilon_B\sqrt N)^2\,S\preceq\widetilde S\preceq e^{\epsilon}(1+\epsilon_B\sqrt N)^2\,S .
\]
The factor $\sqrt N$ cannot be removed. On the star with hub $h$ and leaves
$i=1,\dots,N$ ($X_{hh}=X_{ii}=1$, $X_{hi}=a$), take $\widetilde B_i=a+\sigma_i\epsilon_B\sqrt{1-a^2}$
with arbitrary signs $\sigma_i=\pm1$ and $\widetilde D=D$. Then some $v$ has
$\widetilde S[v]/S[v]=1+\epsilon_B\sqrt N+N\epsilon_B^2/2$.
\end{lemma}
\begin{proof}
Write $u_k=v_{\nu_k}-B_kv_{\alpha_k}$, $a_k=\|D_k^{-1/2}u_k\|$ and
$b_k=\|D_k^{-1/2}(\widetilde B_k-B_k)v_{\alpha_k}\|\le\epsilon_B\|X_{\alpha_k}^{-1/2}v_{\alpha_k}\|$. Then
$S[v]=\sum_ka_k^2$ (the root contributes its own term), and
$e^{-\epsilon}(a_k-b_k)^2\le\widetilde G_k[v]\le e^{\epsilon}(a_k+b_k)^2$. Because
$X_{\alpha_k}=(S^{-1})_{\alpha_k\alpha_k}$, the Schur complement of $S$ onto $\alpha_k$ is
$X_{\alpha_k}^{-1}$, so $v_{\alpha_k}^\top X_{\alpha_k}^{-1}v_{\alpha_k}\le S[v]$. Hence
$\sum_kb_k^2\le\epsilon_B^2N\,S[v]$, and Minkowski's inequality in $\ell_2$ gives both bounds. For the
star, $d:=D_i=1-a^2$ and $\delta:=\epsilon_B\sqrt d$. Take $v_h=1$ and
$v_i=a-\sigma_i\sqrt{d/N}$, so that $u_i=-\sigma_i\sqrt{d/N}$. Then $S[v]=1+\sum_iu_i^2/d=2$ and
$\widetilde S[v]-S[v]=\sum_i\bigl((u_i-\sigma_i\delta)^2-u_i^2\bigr)/d=2\epsilon_B\sqrt N+N\epsilon_B^2$.
\end{proof}

With errors in $D$ alone, the cliquewise approximations add up to a blockwise one. This is the
Loewner order of a sum of terms with fixed ranges. Errors in the regressions $B_k$, however, must be
kept below $\epsilon/\sqrt{N_U}$, where $N_U=s/\tau$ is the number of cliques in a cluster of $s$
vertices. Now insert this into the accounting of \cref{sec:lowrank}. Batching per cluster makes
$\|g\|_2\approx\sqrt{n/s}\,C(1)$ with $C(1)=T_{\mathrm{mat}}(\tau^2,\tau^2,\tau)=\tau^4$. The tolerance
multiplies the bound of \cref{lem:amortize} by $1/\epsilon_B=\sqrt{s/\tau}$. With
$\sum_tD_t=\Ot(\sqrt n)$, the regression part costs
\[
\sqrt{s/\tau}\cdot\sqrt{n/s}\;\tau^4\cdot\sqrt n=n\tau^{3.5}\qquad\text{for every cluster size }s.
\]
The loss exactly cancels the gain from batching. The diagonal part alone, with about $\sqrt\tau$
rebuilds of the factorization at $n\tau^{2.5}$ each, would give $n\tau^3$.

These computations explain why the two schemes lose their expected gain. They are not a lower
bound for lazy Newton-matrix maintenance in general: other blocks, or approximations of the $B_k$
whose errors are not controlled clique by clique, may avoid both obstacles
(\cref{sec:discussion}).

\section{Extensions and applications}\label{sec:decomposable}

\subsection{Decomposable and network-flow SDPs}\label{sec:decomp}

\GS, Section~7, also handles SDPs whose constraints are not cliques of a small-width graph but
\emph{decompose} over a tree decomposition of the (smaller) \emph{sparsity graph}, which has an
edge $uv$ whenever $C_{uv}\ne0$ or $(A_i)_{uv}\ne0$ for some $i$. Suppose that for each
constraint $i$ we are given a connected set $S_i$ of bags with
$\supp(A_i)\subseteq\bigcup_{j\in S_i}J_j\times J_j$, and let
$\gamma:=\max_j|\{i: j\in S_i\}|$.

\begin{theorem}\label{thm:decomp}
Given such a decomposition with $\nb$ bags of size $\le\tau'$ and degree $\le3$, the SDP can be
solved in $\Ot\bigl(\nb\sqrt{\tau'}\,(\tau'^2+\gamma)^{\omega}\log\frac{R}{r\epsilon}\bigr)$ time.
After \cref{lem:compress}, with $\gamma'$ the congestion of the compressed decomposition, this is
$\Ot\bigl(n\,\tau^{-1/2}(\tau^2+\gamma')^{\omega}\log\frac{R}{r\epsilon}\bigr)$.
\end{theorem}
\begin{proof}
This is \GS{}, Theorem~7.2, with the parameters of their Lemma~7.5 and $\nb$ in place of
$n_{\mathrm{sdp}}$: $\mathsf A=\Ot(\nb(\tau'^2+\gamma)^\omega)$, $\mathsf B=\Ot((\tau'^2+\gamma)^\omega)$,
and $n_b\nu_{\max}=O(\nb\tau')$. Contraction maps each connected $S_i$ to a connected set of
clusters that still covers $\supp(A_i)$, so the hypotheses survive compression.
\end{proof}

Compression can increase the congestion, since a cluster collects the constraints of all its
original bags. For the most important special case it does not hurt.

\begin{corollary}[Network-flow SDPs]\label{cor:netflow}
In a network-flow SDP~\cite{ZL21}, every $A_i$ is supported on the row and column of one vertex
$k_i$. Let $m_{\max}:=\max_k|\{i:k_i=k\}|$. Then the SDP can be solved in
$\Ot\bigl(n\,\tau^{\omega-1/2}(\tau+m_{\max})^{\omega}\log\frac{R}{r\epsilon}\bigr)$ time,
compared with $\Ot(n\tau^{1/2}(\tau^2+\gamma)^\omega)$ in \GS{} and
$\Ot(n^{1.5}\tau^{3.5}(\tau+d_{\max}m_{\max})^{3.5})$ in~\cite{ZL21}.
\end{corollary}
\begin{proof}
Take $S_i:=\{j:k_i\in J_j\}$. It is connected, and it covers $\supp(A_i)$ because every nonzero
$(A_i)_{k_iu}$ is an edge of the sparsity graph and so lies in a bag with $k_i$. In any
decomposition, including the compressed one, a bag $J$ meets at most $|J|m_{\max}$ of these
sets, so $\gamma'\le3\tau m_{\max}$. Substitute into \cref{thm:decomp}.
\end{proof}

\subsection{Applications}\label{sec:apps}

In each application below, a tree decomposition of the underlying graph with bags of size
$\le\tau$ is given, and the stated times omit $\log\frac{R}{r\epsilon}$.

\paragraph{MaxCut.} The Goemans--Williamson relaxation~\cite{GW95},
$\max\frac14L_G\bullet X$ subject to $X_{ii}=1$ and $X\succeq0$, has SDP graph $G$ and $n$
single-entry constraints. \Cref{thm:main} gives $\Ot(n\tau^{2\omega-1/2})$.

\paragraph{Max-$k$-Cut.} The Frieze--Jerrum relaxation~\cite{FJ97} adds the inequalities
$X_{ij}\ge-\frac1{k-1}$ for $ij\in E(G)$, so $m_\le=|E|\le n\tau$. \Cref{thm:main} gives
$\Ot\bigl(\sqrt{n(n+|E|)/\tau}\;\tau^{2\omega}\bigr)$, which lies between $\Ot(n\tau^{2\omega-1/2})$
and $\Ot(n\tau^{2\omega})$. Both bounds improve on \GS's $\Ot(n\tau^{2\omega+1/2})$.

\paragraph{Lov\'asz $\vartheta$.} By Gr\"otschel, Lov\'asz and Schrijver~\cite{GLS88},
$\vartheta(G)=\max\{\sum_iX_{ii}: X\in\Sym^{\{0\}\cup V}_+,\ X_{00}=1,\ X_{ii}=X_{0i}\ (i\in V),\
X_{ij}=0\ (ij\in E)\}$. Every constraint is supported on at most two indices, and those indices
form an edge of $G$ or an edge to the apex~$0$. So the SDP graph is $G$ plus an apex vertex,
and adding $0$ to every bag gives bag size $\tau+1$. Hence $\vartheta(G)$ can be computed in
$\Ot(n\tau^{2\omega-1/2})$. \GS{} state a formulation whose sparsity is governed by the
complement $\bar G$. With that formulation the same improvement applies, with $\tau$ the bag size
of a decomposition of $\bar G$.

\paragraph{Matrix completion.} The nuclear-norm relaxation~\cite{CR09} of completing
$B\in\R^{n_1\times n_2}$ from the entries $\Omega$ is
$\min\frac12(\tr W_1+\tr W_2)$ subject to
$\begin{psmallmatrix}W_1&Y\\Y^\top&W_2\end{psmallmatrix}\succeq0$ and $Y_{ij}=B_{ij}$ for
$(i,j)\in\Omega$. Its SDP graph is the bipartite graph $G_\Omega$ on rows and columns. If
$G_\Omega$ has a decomposition with bag size $\tau$, the time is $\Ot((n_1+n_2)\tau^{2\omega-1/2})$.
\GS{} pass through a square formulation that doubles $\tau$.

\section{Experiments}\label{sec:experiments}

The theorems above are asymptotic statements about a robust IPM that has not been implemented.
The experiments below therefore test four narrower claims that \emph{can} be measured.
(E1)~\cref{lem:compress} behaves as stated and makes the converted program linear in the
pattern. (E2)~The size reduction carries over to an off-the-shelf primal-dual IPM, with a
crossover in $\tau$ of the kind \cref{rem:constants} predicts. (E3)~The linear-algebra lemmas
of \cref{sec:lowrank} hold numerically, and on synthetic trajectories the amortized low-rank
maintenance separates from whole-block refreshes by the predicted factor of about~$\sqrt\tau$. (E4)~The structural lemmas behind the sparse-cone
Newton step of \cref{sec:fewcons} hold numerically, and the coupling rank $\Theta(\tau^2)$ is
attained. All code is in the supplementary
directory \texttt{code/}. It is pure Python (NumPy/SciPy) and calls Clarabel~0.11~\cite{GC24}
through its native API, so that model-building overhead is excluded from the solve times.

\paragraph{Instances.}
A random partial $k$-tree is built as follows. Start from a $(k+1)$-clique. Attach each new
vertex to a uniformly random $k$-subclique of an existing maximal clique, and keep each $k$-tree
edge independently with probability $1/2$. Its \emph{natural} decomposition has the $n-k$
maximal cliques as bags (bag size $\tau=k+1$). This is the decomposition that standard chordal
conversion uses, and it is the input to \cref{lem:compress}. Every decomposition produced in the
experiments was checked for validity (vertex cover, edge cover, running intersection) and for the
bounds (i)--(iii) of \cref{lem:compress}.

\paragraph{E1: compression at scale.}
\Cref{tab:compress} and \cref{fig:compress} report $n\in\{10^3,10^4,10^5\}$ and
$\tau\in\{3,\dots,33\}$. The compressed decomposition always has $N\tau/n\in[0.95,1.09]$, that
is, $N\approx n/\tau$ bags. Its bag size stays below the guaranteed $3\tau-2$ (it reaches about
$2.6$--$2.9\,\tau$). It reduces the number of overlap equations by a factor that grows linearly
in $\tau$ (about $\tau/2$) and the number of variables by about $\tau/5$. For $\tau=3$ the
variable count grows slightly ($0.84\times$), as expected when $\tau$ is tiny. Compression of a
decomposition with $10^5$ bags takes about two seconds in pure Python.

\begin{table}[h]
\centering\small
\caption{E1: bag compression on random partial $k$-trees ($s=\tau$). ``Ratio'' means
natural divided by compressed.}
\label{tab:compress}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & $\tau$ & bags (nat.$\to$comp.) & max bag & $n_{\rm lp}$ ratio & overlap ratio & $N\tau/n$ & time (s)\\
\midrule
1{,}000 & 3 & 998$\to$361 & 3$\to$7 & 0.86 & 1.19 & 1.08 & 0.01\\
1{,}000 & 5 & 996$\to$209 & 5$\to$13 & 1.22 & 2.25 & 1.04 & 0.01\\
1{,}000 & 9 & 992$\to$110 & 9$\to$25 & 2.13 & 5.28 & 0.99 & 0.01\\
1{,}000 & 17 & 984$\to$56 & 17$\to$44 & 3.90 & 11.56 & 0.95 & 0.01\\
1{,}000 & 33 & 968$\to$31 & 33$\to$85 & 6.60 & 16.74 & 1.02 & 0.01\\
10{,}000 & 3 & 9{,}998$\to$3{,}631 & 3$\to$7 & 0.84 & 1.14 & 1.09 & 0.12\\
10{,}000 & 5 & 9{,}996$\to$2{,}146 & 5$\to$13 & 1.19 & 2.11 & 1.07 & 0.13\\
10{,}000 & 9 & 9{,}992$\to$1{,}166 & 9$\to$25 & 1.98 & 4.35 & 1.05 & 0.13\\
10{,}000 & 17 & 9{,}984$\to$602 & 17$\to$49 & 3.56 & 8.77 & 1.02 & 0.13\\
10{,}000 & 33 & 9{,}968$\to$314 & 33$\to$95 & 6.64 & 17.03 & 1.04 & 0.17\\
100{,}000 & 3 & 99{,}998$\to$36{,}316 & 3$\to$7 & 0.84 & 1.14 & 1.09 & 1.96\\
100{,}000 & 5 & 99{,}996$\to$21{,}235 & 5$\to$13 & 1.21 & 2.19 & 1.06 & 1.97\\
100{,}000 & 9 & 99{,}992$\to$11{,}523 & 9$\to$25 & 1.99 & 4.42 & 1.04 & 2.20\\
100{,}000 & 17 & 99{,}984$\to$6{,}006 & 17$\to$49 & 3.59 & 9.00 & 1.02 & 3.12\\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[h]
\centering
\includegraphics[width=\textwidth]{figs/compress.pdf}
\caption{E1 ($n=10^4$). Left: reduction in the number of variables and of overlap equations
of \eqref{eq:PT}. Right: normalized bag count $N\tau/n$ and normalized maximum bag size.
The dotted lines at $2$ and $3$ are the guarantees of \cref{lem:compress}.}
\label{fig:compress}
\end{figure}

\paragraph{E2: end-to-end MaxCut SDP.}
We solve the Goemans--Williamson SDP by forming \eqref{eq:PT} directly as a Clarabel conic
program (zero cone plus one PSD-triangle cone per bag). We compare the natural decomposition
with compressed ones for $s\in\{\lceil\tau/2\rceil,\tau\}$; for $\tau=5$ we also try
$s\in\{1,2\}$. On small instances ($n\le80$) every variant agrees with the dense SDP to
relative accuracy $10^{-7}$. On larger instances the accuracy comparison is given in item~4 below
(column \texttt{rel\_gap} in the CSV files). \Cref{tab:maxcut} lists sizes,
iteration counts and solve times, and \cref{fig:speedup} plots the speedup of $s=\tau$ over the
natural decomposition.

\paragraph{Results.}
We observe four things.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \emph{Iteration counts always drop.} In every run the compressed program needs fewer
  Clarabel iterations than the natural one (typically $15$--$19$ instead of $20$--$26$).
  Iteration counts are exact and do not depend on machine load.
\item \emph{The wall-clock gain grows with $\tau$.} At $\tau=5$, compression with $s=\tau$ is
  $1.4$--$3\times$ \emph{slower} than the natural decomposition, and $s=2$ is about neutral.
  At $\tau=9$ the outcome depends on the instance: $12\times$ faster at $n=500$ and
  $2.8\times$ faster on the second instance with $n=1000$, but $0.8\times$ (slower) at
  $n=1000$ and $n=2000$ in grid~A. At $\tau=13$ compression is faster in all four runs
  ($3.3\times$, $6.0\times$, $6.7\times$, and $1.05\times$ at $n=2000$).
\item \emph{At $\tau=17$ the natural decomposition is the bottleneck.} At $n=500$ it stops
  with status \texttt{AlmostSolved} after $1271$\,s and $1630$\,s on the two instances.
  With $s=\tau$ the same programs are solved to full accuracy in $42$\,s and $59$\,s, a speedup of about $30\times$.
  At $n=1000$ the natural run reaches the time limit after only $8$ iterations ($1357$\,s), and the
  compressed program ($s=\tau$) is solved in $498$\,s.
  At $n=2000$ the natural run completes only $2$ iterations in $2328$\,s and $s=\lceil\tau/2\rceil$
  completes $8$ iterations before the limit, while $s=\tau$ is solved in $227$\,s (more than $10\times$ faster).
\item \emph{Accuracy.} When the natural run ends with status \texttt{Solved}, all variants agree
  with it to relative accuracy $10^{-7}$. When it stops early, the compressed variants for
  different $s$ still agree with \emph{each other} to $10^{-7}$ whenever both are solved. The remaining gap to
  the natural value ($0.8\%$ at $n=1000$, $\tau=17$; larger for the runs stopped after a few
  iterations) is the error of the unfinished natural run.
\end{enumerate}
This qualitative picture, no gain for very small $\tau$ and a large gain once $\tau$ is
moderate, is the crossover that \cref{rem:constants} predicts. The \emph{location} of the
crossover in these runs, however, is set by Clarabel's sparse factorization and its fill-reducing
ordering, not by the cost model of \cref{thm:framework}. The variation between instances with
the same $(n,\tau)$ is large. For example, the natural decomposition with $n=1000$, $\tau=9$
takes $26$\,s on one instance and $277$\,s on another (\cref{tab:repeat}). Hence we do not fit
exponents to these times.

\begin{table}[h]
\centering\small
\caption{E2: two independent instances for three $(n,\tau)$ pairs (compressed means $s=\tau$).
$^\dagger$ = stopped with status \texttt{AlmostSolved}.}
\label{tab:repeat}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
& & \multicolumn{2}{c}{sample 1 (Table~\ref{tab:maxcut})} & \multicolumn{2}{c}{sample 2 (fresh instance)}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
$n$ & $\tau$ & natural & compressed & natural & compressed\\
\midrule
1000 & 9 & 25.9 & 30.5 & 277.3 & 100.5\\
1000 & 13 & 584.2 & 96.8 & 1678.4$^\dagger$ & 251.7\\
500 & 17 & 1271.5$^\dagger$ & 41.8 & 1630.1$^\dagger$ & 58.8\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[p]
\centering\small
\caption{E2: MaxCut SDP via clique-tree conversion, solved by Clarabel (single run each;
$^\ast$ = stopped at the time limit; $^\dagger$ = stopped with status \texttt{AlmostSolved}).}
\label{tab:maxcut}
\begin{adjustbox}{max width=\textwidth,max totalheight=0.86\textheight}\begin{tabular}{@{}rrlrrrrrr@{}}
\toprule
$n$ & $\tau$ & decomposition & bags & max bag & variables & equalities & iters & time (s)\\
\midrule
500 & 5 & natural & 496 & 5 & 7{,}440 & 5{,}450 & 21 & 2.8\\
 &  & compressed $s=1$ & 603 & 5 & 9{,}045 & 7{,}055 & 19 & 2.4\\
 &  & compressed $s=2$ & 274 & 7 & 6{,}580 & 4{,}211 & 17 & 1.7\\
 &  & compressed $s=5$ & 106 & 13 & 6{,}174 & 2{,}793 & 14 & 4.0\\
\addlinespace[2pt]
1000 & 5 & natural & 996 & 5 & 14{,}940 & 10{,}950 & 20 & 3.4\\
 &  & compressed $s=1$ & 1259 & 5 & 18{,}885 & 14{,}895 & 18 & 4.8\\
 &  & compressed $s=2$ & 558 & 7 & 13{,}503 & 8{,}742 & 16 & 3.8\\
 &  & compressed $s=5$ & 208 & 13 & 12{,}136 & 5{,}289 & 16 & 10.6\\
\addlinespace[2pt]
2000 & 5 & natural & 1996 & 5 & 29{,}940 & 21{,}950 & 19 & 7.4\\
 &  & compressed $s=1$ & 2491 & 5 & 37{,}365 & 29{,}375 & 18 & 7.0\\
 &  & compressed $s=2$ & 1113 & 7 & 26{,}628 & 17{,}113 & 17 & 5.1\\
 &  & compressed $s=5$ & 420 & 13 & 24{,}940 & 11{,}210 & 16 & 12.3\\
\addlinespace[2pt]
4000 & 5 & natural & 3996 & 5 & 59{,}940 & 43{,}950 & 23 & 16.1\\
 &  & compressed $s=1$ & 5017 & 5 & 75{,}255 & 59{,}265 & 18 & 24.1\\
 &  & compressed $s=2$ & 2265 & 7 & 54{,}152 & 35{,}106 & 16 & 18.5\\
 &  & compressed $s=5$ & 848 & 13 & 49{,}058 & 21{,}827 & 14 & 29.4\\
\addlinespace[2pt]
500 & 9 & natural & 492 & 9 & 22{,}140 & 18{,}176 & 23 & 79.8\\
 &  & compressed $s=2$ & 284 & 11 & 16{,}742 & 12{,}414 & 16 & 50.2\\
 &  & compressed $s=4$ & 127 & 15 & 11{,}411 & 6{,}379 & 17 & 22.5\\
 &  & compressed $s=9$ & 53 & 23 & 10{,}630 & 3{,}907 & 15 & 6.8\\
\addlinespace[2pt]
1000 & 9 & natural & 992 & 9 & 44{,}640 & 36{,}676 & 21 & 25.9\\
 &  & compressed $s=4$ & 268 & 15 & 24{,}782 & 14{,}622 & 16 & 39.9\\
 &  & compressed $s=9$ & 112 & 23 & 21{,}788 & 8{,}512 & 15 & 30.5\\
\addlinespace[2pt]
2000 & 9 & natural & 1992 & 9 & 89{,}640 & 73{,}676 & 24 & 118.5\\
 &  & compressed $s=4$ & 536 & 15 & 49{,}762 & 29{,}415 & 19 & 115.6\\
 &  & compressed $s=9$ & 237 & 25 & 46{,}243 & 19{,}459 & 16 & 150.8\\
\addlinespace[2pt]
500 & 13 & natural & 488 & 13 & 44{,}408 & 38{,}486 & 20 & 210.3\\
 &  & compressed $s=6$ & 86 & 23 & 16{,}999 & 9{,}428 & 16 & 67.2\\
 &  & compressed $s=13$ & 38 & 34 & 15{,}749 & 5{,}881 & 15 & 64.6\\
\addlinespace[2pt]
1000 & 13 & natural & 988 & 13 & 89{,}908 & 77{,}986 & 26 & 584.2\\
 &  & compressed $s=6$ & 170 & 23 & 34{,}220 & 18{,}841 & 20 & 299.4\\
 &  & compressed $s=13$ & 77 & 37 & 33{,}162 & 13{,}290 & 19 & 96.8\\
\addlinespace[2pt]
2000 & 13 & natural & 1988 & 13 & 180{,}908 & 156{,}986 & 25 & 579.0\\
 &  & compressed $s=6$ & 362 & 23 & 72{,}471 & 41{,}583 & 19 & 629.9\\
 &  & compressed $s=13$ & 159 & 36 & 65{,}467 & 25{,}626 & 19 & 549.6\\
\addlinespace[2pt]
500 & 17 & natural & 484 & 17 & 74{,}052 & 66{,}188 & 21 & 1271.5$^\dagger$\\
 &  & compressed $s=8$ & 66 & 30 & 23{,}204 & 13{,}031 & 17 & 115.8\\
 &  & compressed $s=17$ & 32 & 43 & 20{,}743 & 8{,}189 & 15 & 41.8\\
\addlinespace[2pt]
1000 & 17 & natural & 984 & 17 & 150{,}552 & 134{,}688 & 8 & $>$1357.1$^\ast$\\
 &  & compressed $s=8$ & 137 & 30 & 49{,}523 & 28{,}882 & 21 & 877.0\\
 &  & compressed $s=17$ & 62 & 46 & 44{,}077 & 18{,}090 & 18 & 498.2\\
\addlinespace[2pt]
2000 & 17 & natural & 1984 & 17 & 303{,}552 & 271{,}688 & 2 & $>$2327.8$^\ast$\\
 &  & compressed $s=8$ & 253 & 31 & 89{,}586 & 48{,}067 & 8 & $>$1328.7$^\ast$\\
 &  & compressed $s=17$ & 125 & 47 & 84{,}800 & 32{,}928 & 17 & 227.4\\
\addlinespace[2pt]
\bottomrule
\end{tabular}\end{adjustbox}
\end{table}

\begin{figure}[h]
\centering
\includegraphics[width=0.55\textwidth]{figs/speedup.pdf}
\caption{E2: Clarabel solve time with the natural decomposition divided by the solve time with
the compressed decomposition ($s=\tau$). Values above~$1$ favor compression. An arrow marks
a lower bound: the natural run stopped at the time limit.}
\label{fig:speedup}
\end{figure}

\paragraph{E3: the low-rank machinery of \cref{sec:lowrank}.}\label{sec:lr-experiments}
\emph{Exact checks} (\texttt{code/lowrank\_checks.py}).
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \Cref{lem:pathupdate}: 20 random trees with $8$--$29$ nodes, blocks of size $2$--$5$, and
centroid (nested-dissection) elimination orders. Updates of rank up to $2b$ were supported on a
node and its tree neighbours, with indefinite $C$. The path update agreed with a fresh block
$LDL^\top$ factorization to $3\cdot10^{-14}$, and no block column outside $\mathcal P$ changed.
The square-root-factor update agreed to $2\cdot10^{-14}$.
\item \Cref{lem:decouple}: 200 random instances with $c\in[0.001,0.1]$. The step error never
exceeded $56\%$ of the bound $(e^{2c}-1)e^{2c}\|\delta_\mu\|_{H^{-1}}$.
\item \Cref{lem:kron}: in 30 random instances the change of the Newton matrix had rank at most
$2\rho|J|$.
\end{itemize}
\emph{Amortization on synthetic trajectories} (\texttt{code/exp\_amortize.py}). We simulate the
sequences of \cref{sec:lowrank} on $n=4096$ with $\nb=n/\tau$ blocks, for $T=4\sqrt n=256$
iterations and three seeds per $\tau$.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item The ``true'' iterate $X$ moves by $\sum_jd_j^2=\zeta^2=1/16$ per step. Its drift
directions are persistent but slowly rotating, and its block weights are heavy-tailed but
capped, so that each block travels about $\sqrt\tau$ over the run, as on the central path.
\item $\bar X$ is refreshed greedily and unsynchronized whenever a block drifts by
$\epsilon_x=0.05$. This is the hardest input that \cref{lem:dyadic} admits.
\item $\widehat Y$ follows \cref{lem:dyadic} with $\epsilon'=4\epsilon_x$.
\item $\widetilde X$ follows the rule of \cref{lem:amortize} with $\epsilon_S=0.05$, against
$\widehat Y$ and, for comparison, directly against $\bar X$.
\end{itemize}
The cost model charges $\tau^{2\omega}$ per refresh of a $\bar X$ block for the whole-block
scheme of \cref{thm:main}. For the low-rank scheme it charges $C(\rho)$ from \eqref{eq:Crho} per
block update of rank $\rho$, plus $\tau^4$ per refresh of $\bar X$. We use $\omega=9/4$ and
$\omega(1,1,\kappa)\le1+\kappa+\frac1{4\kappa}$ (\cref{sec:prelim}).
\Cref{tab:amortize,fig:amortize} report the results.

The findings are as follows.
\begin{enumerate}[leftmargin=*,itemsep=1pt]
\item The whole-block cost exceeds the low-rank cost by a factor that grows from $1.6$ at
$\tau=4$ to $5.7$ at $\tau=64$. That is a factor $3.6$ over a $16$-fold range of $\tau$, close to
the predicted $\sqrt{16}=4$. The fitted slopes are $3.95$ and $3.50$, against the predicted
$2\omega-\frac12=4$ and $3.5$. With the older cost model ($\omega=2.371339$ and
$\omega(1,1,\frac12)=2.043$) the same trajectories gave slopes $4.19$ and $3.63$, against $4.24$
and $3.74$ (file \texttt{results/amortize\_omega2371.csv}).
\item The rank budget behaves as \cref{lem:amortize} predicts. With the dyadic target,
$\frac1T\sum_t\sqrt{r_t}$ stays between $1.5$ and $3.0$, and $\frac1T\sum_tD_t$ stays near $0.2$
for all $\tau$. Targeting the unsynchronized $\bar X$ directly gives $2$--$6.5$ times larger
$\sum_t\sqrt{r_t}$ and about twice the jump mass. This is the effect that \cref{lem:dyadic}
removes in the worst case.
\item The invariant of \cref{lem:amortize} held exactly: $\max|\lambda(Z)|\le\epsilon_S=0.05$ in
every iteration. $\widetilde X$ stayed within log-spectral distance $0.42$ of the true $X$
($0.09$ at $\tau=64$). The constants of this simulation are much looser than those of the proof.
\item The number of refreshes of $\bar X$ scales like $n/\sqrt\tau$
($23{,}710\to5{,}014$ over the $16$-fold range of $\tau$; the prediction is a factor of $4$).
This is the count that \cref{thm:main} multiplies by $\tau^{2\omega}$.
\end{enumerate}
These are synthetic trajectories and a cost model, not an implementation of the robust IPM.
They check that the amortization mechanism behaves as analyzed. They do not prove
\cref{thm:lowrank}.

\begin{table}[h]
\centering\small
\caption{E3: amortized low-rank maintenance on synthetic trajectories ($n=4096$, $T=256$; means
of three seeds). ``Direct'' targets $\bar X$ instead of the dyadic $\widehat Y$. The costs are
model costs (see text), not running times.}
\label{tab:amortize}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$\tau$ & $\nb$ & $\bar X$ refreshes & $\sum_tr_t$ & $\frac1T\sum_t\sqrt{r_t}$ (dyadic / direct) & $\frac1T\sum_tD_t$ (dyadic / direct) & cost, whole-block & cost, low-rank & ratio\\
\midrule
4 & 1024 & 23{,}710 & 9{,}935 & 1.49 / 9.76 & 0.209 / 0.510 & 1.21e+07 & 7.45e+06 & 1.6\\
8 & 512 & 14{,}975 & 10{,}539 & 1.56 / 10.19 & 0.176 / 0.417 & 1.73e+08 & 7.86e+07 & 2.2\\
16 & 256 & 10{,}352 & 11{,}443 & 2.15 / 9.29 & 0.181 / 0.349 & 2.71e+09 & 9.07e+08 & 3.0\\
32 & 128 & 7{,}361 & 11{,}033 & 2.24 / 7.29 & 0.161 / 0.302 & 4.37e+10 & 1.04e+10 & 4.2\\
64 & 64 & 5{,}014 & 10{,}329 & 2.98 / 6.17 & 0.178 / 0.276 & 6.73e+11 & 1.19e+11 & 5.7\\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[h]
\centering
\includegraphics[width=0.55\textwidth]{figs/amortize.pdf}
\caption{E3: model cost divided by $n$, for whole-block refreshes (\cref{thm:main}) and for
low-rank maintenance (\cref{thm:lowrank}), with $\omega=9/4$. The theory predicts slopes
$2\omega-\frac12=4$ and $3.5$; the fitted slopes are in the legend.}
\label{fig:amortize}
\end{figure}

\paragraph{E4: the sparse-cone lemmas of \cref{sec:fewcons}.}\label{sec:sc-experiments}
The scripts \texttt{code/sparsecone\_checks.py} and \texttt{code/sparsecone\_rank.py} test the
structural claims behind \cref{lem:twobarriers,lem:telescope,prop:newtonstep} on banded chordal
patterns with random positive definite data. We differentiate the barriers exactly, entry by entry.
\begin{itemize}
\item \emph{Telescoping.} Take a subtree of three cliques of size $4$. The Schur complement of the
completion-barrier Hessian onto the top separator has largest entry $1.0\cdot10^{-16}$. For the
conversion barrier it is $1.1$. It also differs from $X_\alpha^{-1}\otimes X_\alpha^{-1}$ by $0.55$,
so after three levels it is no longer the one-level Kronecker form.
\item \emph{Clique formula and \cref{lem:twobarriers}.} The completion from the clique formula
agrees with $X$ on $E$ to $7\cdot10^{-16}$. Formula~\eqref{eq:cliqueformula} agrees with
$-\log\det\widehat X$ to $3\cdot10^{-15}$. The identity of \cref{lem:twobarriers} holds exactly in
floating point.
\item \emph{Khatri--Rao rank.} Take bandwidth $w$, so separators have size $w$. The block of
$\widehat X\circ\widehat X$ across one separator has rank exactly $w(w+1)/2$ for $w=2,3,4,5$
(ranks $3,6,10,15$). In 80-digit arithmetic, the next singular value is $10^{-84}$ times the
largest. Double precision under-reports the rank because the entries of $\widehat X$ decay along
the band. So the $\Theta(\tau^2)$ coupling rank is attained.
\item \emph{Conditional coordinates} (\texttt{code/robust\_checks.py}). Take $n=12$ and bandwidth
$3$. The finite-difference second derivative of $\phi^*$ and the sum of \cref{lem:fisher} agree to
relative accuracy $1.2\cdot10^{-7}$.
\item \emph{Robustness loss.} On the star of \cref{lem:robustloss} with $\epsilon_B=0.02$ per clique,
the worst relative change of $S$ over all directions is $0.105$, $0.221$ and $0.488$ for
$N=25,100,400$. The prediction $\epsilon_B\sqrt N+N\epsilon_B^2/2$ gives $0.105$, $0.220$ and
$0.480$.
\end{itemize}

\paragraph{Caveats.}
Clarabel is a standard primal-dual IPM with a sparse $LDL^\top$ factorization of the KKT system,
not the robust IPM of \cref{thm:framework}. The experiment therefore shows that compression
helps a practical solver; it does not measure the exponent $2\omega-1/2$. Times are single runs
on a shared 8-core Windows workstation, with two experiment processes running concurrently, and
individual times can vary by a factor of about two between runs. Iteration counts and problem
sizes are exact.

\section{Discussion and open problems}\label{sec:discussion}

The picture for robust IPMs on low-treewidth SDPs is now as follows. Of the three factors in
(blocks)$\,\times\,$(refreshes per block)$\,\times\,$(cost per refresh), compression fixes the
first and low-rank maintenance the third. For the whole class, the resulting $n\tau^{3.5}$ matches
both the block-diagonal benchmark and the dense frontier (\cref{prop:densebarrier}). With few
constraints the barrier drops to $m\tau^{2\omega-2}$ (\cref{prop:mbarrier}). For MaxCut-type SDPs
a single Newton step already meets it (\cref{prop:newtonstep}), but the two lazy schemes we
examine do not go below $n\tau^{3.5}$ (\cref{sec:fewcons}). Whether any lazy scheme can is open.

\begin{openproblem}
Give a complete, self-contained proof of \cref{prop:plumbing}, ideally with the simpler data
structures of~\cite{DGLSY24}, and a finite-precision analysis of the conversion, of the low-rank
updates, and of the recovery in \cref{lem:recover}.
\end{openproblem}

\begin{openproblem}
For elliptope SDPs such as MaxCut, beat $n\tau^{2\omega-1}=n\tau^{3.5}$, or show that robust IPMs
with lazily maintained Newton matrices cannot. Both block choices we examine stop there. Dense coarse
blocks are robust, but a rank-one change of a block is a full-rank change of its Newton node
(\cref{prop:coarse}). Sparse cluster blocks admit low-rank updates, but the completion barrier is
only $\ell_2$-robust across cliques (\cref{lem:fisher,lem:robustloss}). A way out would need a
lazily maintainable approximation of the regressions $B_k$ whose errors do not add up along
separators. The barrier for SDPs with $m=\Theta(n)$ constraints charged evenly to the bags is
$n\tau^{2.5}$
(\cref{prop:mbarrier}), and one Newton step already fits it (\cref{prop:newtonstep}).
\end{openproblem}

\begin{openproblem}
Decide whether MaxCut can be solved in $o(n\tau^{2.5})$ time, for example in the independent-block
time $n\tau^{1.75}$. The reduction of \cref{prop:mbarrier} does not apply to it. The star instance
of \cref{sec:limits} shows that such an algorithm cannot solve its Newton systems by dense
elimination of the fourth-moment block of dimension $\Theta(\tau^2)$.
\end{openproblem}

\bibliographystyle{plainnat}
\bibliography{refs}

\begin{thebibliography}{37}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Amanov et~al.(2026)Amanov, van~den Berg, and Zuiddam]{AvdBZ26}
Alimzhan Amanov, Maxim van~den Berg, and Jeroen Zuiddam.
\newblock Multiplying matrices via polynomials: Exposition and barriers.
\newblock arXiv:2610.30054, 2026.

\bibitem[Andersen et~al.(2013)Andersen, Dahl, and Vandenberghe]{ADV13}
Martin~S. Andersen, Joachim Dahl, and Lieven Vandenberghe.
\newblock Logarithmic barriers for sparse matrix cones.
\newblock \emph{Optimization Methods and Software}, 28\penalty0 (3):\penalty0
  396--423, 2013.

\bibitem[Cand{\`e}s and Recht(2009)]{CR09}
Emmanuel~J. Cand{\`e}s and Benjamin Recht.
\newblock Exact matrix completion via convex optimization.
\newblock \emph{Foundations of Computational Mathematics}, 9\penalty0
  (6):\penalty0 717--772, 2009.

\bibitem[Chandrasekaran et~al.(2006)Chandrasekaran, Gu, and Pals]{CGP06}
Shivkumar Chandrasekaran, Ming Gu, and Timothy Pals.
\newblock A fast {ULV} decomposition solver for hierarchically semiseparable
  representations.
\newblock \emph{SIAM Journal on Matrix Analysis and Applications}, 28\penalty0
  (3):\penalty0 603--622, 2006.

\bibitem[Dancis(1992)]{Dan92}
Jerome Dancis.
\newblock Positive semidefinite completions of partial {H}ermitian matrices.
\newblock \emph{Linear Algebra and its Applications}, 175:\penalty0 97--114,
  1992.

\bibitem[Davis and Hager(1999)]{DH99}
Timothy~A. Davis and William~W. Hager.
\newblock Modifying a sparse {Cholesky} factorization.
\newblock \emph{SIAM Journal on Matrix Analysis and Applications}, 20\penalty0
  (3):\penalty0 606--627, 1999.

\bibitem[Demmel et~al.(2007)Demmel, Dumitriu, and Holtz]{DDH07}
James Demmel, Ioana Dumitriu, and Olga Holtz.
\newblock Fast linear algebra is stable.
\newblock \emph{Numerische Mathematik}, 108\penalty0 (1):\penalty0 59--91,
  2007.

\bibitem[Dong and Ye(2024)]{DY24}
Sally Dong and Guanghao Ye.
\newblock Faster min-cost flow and approximate tree decomposition on bounded
  treewidth graphs.
\newblock In \emph{32nd Annual European Symposium on Algorithms (ESA)}, 2024.
\newblock arXiv:2308.14727.

\bibitem[Dong et~al.(2021)Dong, Lee, and Ye]{DLY21}
Sally Dong, Yin~Tat Lee, and Guanghao Ye.
\newblock A nearly-linear time algorithm for linear programs with small
  treewidth: a multiscale representation of robust central path.
\newblock In \emph{Proceedings of the 53rd Annual ACM Symposium on Theory of
  Computing (STOC)}, pages 1784--1797, 2021.

\bibitem[Dong et~al.(2024)Dong, Goranci, Li, Sachdeva, and Ye]{DGLSY24}
Sally Dong, Gramoz Goranci, Lawrence Li, Sushant Sachdeva, and Guanghao Ye.
\newblock Fast algorithms for separable linear programs.
\newblock In \emph{Proceedings of the 2024 ACM-SIAM Symposium on Discrete
  Algorithms (SODA)}, 2024.
\newblock arXiv:2310.16351.

\bibitem[Frederickson(1985)]{Fre85}
Greg~N. Frederickson.
\newblock Data structures for on-line updating of minimum spanning trees, with
  applications.
\newblock \emph{SIAM Journal on Computing}, 14\penalty0 (4):\penalty0 781--798,
  1985.

\bibitem[Frieze and Jerrum(1997)]{FJ97}
Alan Frieze and Mark Jerrum.
\newblock Improved approximation algorithms for {MAX} $k$-{CUT} and {MAX}
  {BISECTION}.
\newblock \emph{Algorithmica}, 18\penalty0 (1):\penalty0 67--81, 1997.

\bibitem[Fukuda et~al.(2001)Fukuda, Kojima, Murota, and Nakata]{FKMN01}
Mituhiro Fukuda, Masakazu Kojima, Kazuo Murota, and Kazuhide Nakata.
\newblock Exploiting sparsity in semidefinite programming via matrix completion
  {I}: General framework.
\newblock \emph{SIAM Journal on Optimization}, 11\penalty0 (3):\penalty0
  647--674, 2001.

\bibitem[Garstka et~al.(2020)Garstka, Cannon, and Goulart]{GCG20}
Michael Garstka, Mark Cannon, and Paul Goulart.
\newblock A clique graph based merging strategy for decomposable {SDP}s.
\newblock \emph{IFAC-PapersOnLine}, 53\penalty0 (2):\penalty0 7355--7361, 2020.

\bibitem[Goemans and Williamson(1995)]{GW95}
Michel~X. Goemans and David~P. Williamson.
\newblock Improved approximation algorithms for maximum cut and satisfiability
  problems using semidefinite programming.
\newblock \emph{Journal of the ACM}, 42\penalty0 (6):\penalty0 1115--1145,
  1995.

\bibitem[Goulart and Chen(2024)]{GC24}
Paul~J. Goulart and Yuwen Chen.
\newblock Clarabel: An interior-point solver for conic programs with quadratic
  objectives.
\newblock arXiv:2405.12762, 2024.

\bibitem[Grone et~al.(1984)Grone, Johnson, S{\'a}, and Wolkowicz]{GJSW84}
Robert Grone, Charles~R. Johnson, Eduardo~M. S{\'a}, and Henry Wolkowicz.
\newblock Positive definite completions of partial {H}ermitian matrices.
\newblock \emph{Linear Algebra and its Applications}, 58:\penalty0 109--124,
  1984.

\bibitem[Gr{\"o}tschel et~al.(1988)Gr{\"o}tschel, Lov{\'a}sz, and
  Schrijver]{GLS88}
Martin Gr{\"o}tschel, L{\'a}szl{\'o} Lov{\'a}sz, and Alexander Schrijver.
\newblock \emph{Geometric Algorithms and Combinatorial Optimization}.
\newblock Springer, 1988.

\bibitem[Gu and Song(2022)]{GS22}
Yuzhou Gu and Zhao Song.
\newblock A faster small treewidth {SDP} solver.
\newblock arXiv:2211.06033, 2022.

\bibitem[Huang et~al.(2022)Huang, Jiang, Song, Tao, and Zhang]{HJSTZ22}
Baihe Huang, Shunhua Jiang, Zhao Song, Runzhou Tao, and Ruizhe Zhang.
\newblock Solving {SDP} faster: A robust {IPM} framework and efficient
  implementation.
\newblock In \emph{63rd IEEE Annual Symposium on Foundations of Computer
  Science (FOCS)}, 2022.

\bibitem[Jiang et~al.(2020{\natexlab{a}})Jiang, Kathuria, Lee, Padmanabhan, and
  Song]{JKLPS20}
Haotian Jiang, Tarun Kathuria, Yin~Tat Lee, Swati Padmanabhan, and Zhao Song.
\newblock A faster interior point method for semidefinite programming.
\newblock In \emph{61st IEEE Annual Symposium on Foundations of Computer
  Science (FOCS)}, 2020{\natexlab{a}}.

\bibitem[Jiang et~al.(2020{\natexlab{b}})Jiang, Lee, Song, and wai
  Wong]{JLSW20}
Haotian Jiang, Yin~Tat Lee, Zhao Song, and Sam~Chiu wai Wong.
\newblock An improved cutting plane method for convex optimization,
  convex-concave games, and its applications.
\newblock In \emph{Proceedings of the 52nd Annual ACM Symposium on Theory of
  Computing (STOC)}, 2020{\natexlab{b}}.

\bibitem[Lee et~al.(2015)Lee, Sidford, and wai Wong]{LSW15}
Yin~Tat Lee, Aaron Sidford, and Sam~Chiu wai Wong.
\newblock A faster cutting plane method and its implications for combinatorial
  and convex optimization.
\newblock In \emph{56th IEEE Annual Symposium on Foundations of Computer
  Science (FOCS)}, 2015.

\bibitem[Lov{\'a}sz(1979)]{Lov79}
L{\'a}szl{\'o} Lov{\'a}sz.
\newblock On the {S}hannon capacity of a graph.
\newblock \emph{IEEE Transactions on Information Theory}, 25\penalty0
  (1):\penalty0 1--7, 1979.

\bibitem[Nakata et~al.(2003)Nakata, Fujisawa, Fukuda, Kojima, and
  Murota]{NFFKM03}
Kazuhide Nakata, Katsuki Fujisawa, Mituhiro Fukuda, Masakazu Kojima, and Kazuo
  Murota.
\newblock Exploiting sparsity in semidefinite programming via matrix completion
  {II}: Implementation and numerical results.
\newblock \emph{Mathematical Programming}, 95:\penalty0 303--327, 2003.

\bibitem[Nesterov and Nemirovskii(1994)]{NN94}
Yurii Nesterov and Arkadii Nemirovskii.
\newblock \emph{Interior-Point Polynomial Algorithms in Convex Programming}.
\newblock SIAM, 1994.

\bibitem[{OpenAI}(2026{\natexlab{a}})]{OAI26a}
{OpenAI}.
\newblock An upper bound of 9/4 for the matrix multiplication exponent.
\newblock OpenAI Math preprint, \url{https://github.com/openai/math}, October
  2026{\natexlab{a}}.
\newblock Dated October 2, 2026.

\bibitem[{OpenAI}(2026{\natexlab{b}})]{OAI26b}
{OpenAI}.
\newblock The matrix multiplication exponent is nine fourths.
\newblock OpenAI Math preprint, \url{https://github.com/openai/math}, November
  2026{\natexlab{b}}.
\newblock Dated November 24, 2026; claims a matching lower bound for formal
  arithmetic circuits.

\bibitem[Pass(2026)]{Pas26}
Rafael Pass.
\newblock Matrix multiplication from polynomial packings: A constructive and
  elementary proof of $\omega\le9/4$.
\newblock arXiv:2610.28627, 2026.

\bibitem[Song and Zhang(2026{\natexlab{a}})]{SZ26}
Zhao Song and Ruizhe Zhang.
\newblock Semidefinite programming faster than $n^{3.5}$.
\newblock arXiv:2612.33657, 2026{\natexlab{a}}.

\bibitem[Song and Zhang(2026{\natexlab{b}})]{SZ26a}
Zhao Song and Ruizhe Zhang.
\newblock A matrix {Lee--Sidford} barrier and faster semidefinite programming.
\newblock arXiv:2611.30757, 2026{\natexlab{b}}.

\bibitem[Sun et~al.(2014)Sun, Andersen, and Vandenberghe]{SAV14}
Yifan Sun, Martin~S. Andersen, and Lieven Vandenberghe.
\newblock Decomposition in conic optimization with partially separable
  structure.
\newblock \emph{SIAM Journal on Optimization}, 24\penalty0 (2):\penalty0
  873--897, 2014.

\bibitem[Uzna{\'n}ski(2026)]{Uzn26}
Przemys{\l}aw Uzna{\'n}ski.
\newblock Rectangular matrix multiplication from polynomial products.
\newblock arXiv:2610.10494, 2026.

\bibitem[Vandenberghe and Andersen(2015)]{VA15}
Lieven Vandenberghe and Martin~S. Andersen.
\newblock Chordal graphs and semidefinite optimization.
\newblock \emph{Foundations and Trends in Optimization}, 1\penalty0
  (4):\penalty0 241--433, 2015.

\bibitem[Wood(2025)]{Woo25}
David~R. Wood.
\newblock Tree decompositions with small width, spread, order and degree.
\newblock arXiv:2509.01140, 2025.

\bibitem[Zhang(2024)]{Zha24}
Richard~Y. Zhang.
\newblock Complexity of chordal conversion for sparse semidefinite programs
  with small treewidth.
\newblock \emph{Mathematical Programming}, 2024.
\newblock arXiv:2306.15288.

\bibitem[Zhang and Lavaei(2021)]{ZL21}
Richard~Y. Zhang and Javad Lavaei.
\newblock Sparse semidefinite programs with guaranteed near-linear time
  complexity via dualized clique tree conversion.
\newblock \emph{Mathematical Programming}, 188:\penalty0 351--393, 2021.
\newblock arXiv:1710.03475.

\end{thebibliography}

\appendix
\section{Notes on \GS}\label{app:errata}

\GS{} introduced the combination of clique-tree conversion with the robust interior-point
framework on which this paper builds. While working through their analysis (arXiv:2211.06033v1),
we noted three points. We collect them here for readers who compare the two papers.

\paragraph{The number of bags.}
Their reduction (Section~5.2) builds the conversion on a decomposition with $\Theta(n)$ bags
(``By properties of the tree decomposition, we have $n=O(n_{\mathrm{sdp}})$''). The bag count
multiplies the final bound, so the same analysis on a compressed decomposition gives a bound that
is smaller by a factor $\tau$ (\cref{thm:main}). This also explains why, with $\Theta(n)$ bags, the
bound exceeds the dense bound of~\cite{JKLPS20} once $\tau\gtrsim n^{7/11}$ (\cref{sec:limits}).
Compression itself already appears in their LP section (Lemma~8.5), where it speeds up one
Cholesky factorization.

\paragraph{Two facts used without proof.}
The bound $m\le\tau n$ (their Section~1.1) and the full row rank of the converted program, which
the framework needs because the program also contains the overlap constraints, are used without
proof. Both are true. We prove them in \cref{lem:mbound,lem:rank}.

\paragraph{The initialization phase.}
Their Algorithm~19, taken from DLY21, adds $2n_{\mathrm{lp}}$ scalar auxiliary variables of
weight~$1$. The data structures and the cost analysis use a common weight $w=\nu_{\max}$ for all
blocks (Algorithm~2, line~10, and Table~4). We could not see how the scalar blocks are covered by
this analysis. Under the stated accounting they would be refreshed about $q^2$ times per $q$
iterations rather than $q^2/w$, which would make the first centering phase more expensive than the
stated bound. This may well be repairable inside their framework. We simply use a different
initialization, with matrix slacks of the common weight (\cref{app:init}), which fits the analysis
directly.

\section{Initialization with matrix slacks}\label{app:init}

The robust IPM needs a starting point on the central path. \GS{} (Algorithm~19) and
DLY21 (Definition~A.17) obtain one by the reduction
$x^{\mathrm{new}}=x^{(1)}+x^{(2)}-x^{(3)}$, with $2n_{\mathrm{lp}}$ \emph{scalar} auxiliary
variables $x^{(2)},x^{(3)}\ge0$ under $-\log$ barriers of weight $1$. In our setting this
does not fit the cost analysis well. It adds $2n_{\mathrm{lp}}=\Theta(n\tau)$ blocks to the barrier parameter. The weight of
these blocks differs from the common weight $w=\nu_{\max}$ that the cost analysis of \GS{}
assumes (their Algorithm~2, line~10, and Table~4). Each refresh of a scalar block also changes
the Newton matrix on a $\Theta(\tau^2)$-dimensional node block. We therefore replace the scalar
slacks by \emph{matrix} slacks, one pair per bag, of the same size and weight as the original
blocks.

\emph{Bounded blocks.} DLY21's reduction needs an outer radius for the \emph{domain} of each
block, not only for the feasible set. The cone $\Sym^{J}_+$ is unbounded, and then $X^c$ below
need not exist. MaxCut is an example: $C=-L/4$ has a negative diagonal. We therefore add to every
block the redundant constraint $\tr X_j\le\rho:=6\tau R$. It is redundant because every feasible
point of \eqref{eq:PT} restricts a PSD $X$ with $\|X\|_{\mathrm{op}}\le R$
(\cref{lem:recover}, \cref{ass:main}(iii)), so $\tr X_j\le|J_j|R\le3\tau R$. The block barrier
becomes $\phi_j(X)=-\log\det X-\log(\rho-\tr X)$, with $\nu_j=|J_j|+1$. Its Hessian is
$X^{-1}\otimes_sX^{-1}+(\rho-\tr X)^{-2}\,\mathrm{svec}(I)\mathrm{svec}(I)^\top$, a Kronecker
product plus a rank-one term. The domain now lies in a ball of radius
$R_K=\sqrt{\nb}\,\rho=\mathrm{poly}(n)\,R$, which enters only logarithms. The inner radius changes
by at most a constant factor.

\begin{lemma}[Matrix-slack initialization]\label{lem:init}
Consider \eqref{eq:PT} with bounded blocks $K_j=\{X_j\succeq0:\tr X_j\le\rho\}$, the barriers
$\phi_j$ above, and a common weight $w\ge1$, so that $\kappa=w\sum_j(|J_j|+1)$. Let $X^c$ minimize
$C\bullet X+tw\sum_j\phi_j(X_j)$ blockwise. It exists because $K_j$ is bounded, and it can be
computed by an eigendecomposition and a one-dimensional root search in $\Ot(\tau^\omega)$ per
block. Write $R$ for $R_K$ from now on, let $X^\circ$ be the Euclidean projection of $X^c$ onto
$\{A(X)=b\}$, and put $X^{(2)}_{j,\mathrm{init}}=3R\,I+X^\circ_j-X^c_j$ and
$X^{(3)}_{j,\mathrm{init}}=3R\,I$. The modified program has variables
$(X^{(1)}_j,X^{(2)}_j,X^{(3)}_j)_j\in(\Sym_+^{J_j})^3$, constraints
$A(X^{(1)}+X^{(2)}-X^{(3)})=b$, costs
$C^{(1)}=C$, $C^{(2)}_j=tw\,(X^{(2)}_{j,\mathrm{init}})^{-1}$, $C^{(3)}_j=\frac{tw}{3R}I$, and log-det
barriers of weight $w$ on all $3\nb$ blocks. For $t\ge2^{16}(n'+\kappa')^5\frac{LR}{\delta}\frac Rr$,
where $n'=\sum_j|J_j|$ and $\kappa'=3\kappa$, the conclusions of DLY21's Theorem~A.18 hold:
\begin{itemize}
\item $(X^c,X^{(2)}_{\mathrm{init}},X^{(3)}_{\mathrm{init}})$ is the central point at $t$;
\item an approximately central point at $t'=LR$ yields, through
$X^{\mathrm{new}}=X^{(1)}+X^{(2)}-X^{(3)}$, a point of the original program that is feasible,
satisfies $A(X^{\mathrm{new}})=b$ exactly, and is $\delta$-close to central.
\end{itemize}
The modified program has the same tree decomposition, $3\nb$ blocks of the same sizes,
the same weight, and $\kappa'=3\kappa$.
\end{lemma}
\begin{proof}
We follow DLY21's proof of Theorem~A.18 (Lemmas~A.19--A.26) and indicate the only changes.
\begin{itemize}[leftmargin=*]
\item \emph{Lemma~A.19.} $\|X^\circ-X^c\|_F\le2R$ gives $R\,I\preceq X^{(2)}_{j,\mathrm{init}}\preceq5R\,I$,
so the point is feasible. The gradient of $C^{(k)}_j\bullet X-tw\log\det X$ vanishes there.
\item \emph{Lemma~A.20} serves only to justify inequality~(A.28). We use instead the exact
identity $\sum_k\langle C^{(k)}-S^{(k)},Z^{(k)}-X^{(k)}\rangle=0$ for the lifted inner point
$Z^{(1)}=Z$, $Z^{(2)}_j=Z^{(3)}_j=\frac{t'}{t}R\,I$. It holds because
$C-S\in\mathrm{Range}([A,A,-A]^\top)$ and $Z-X\in\mathrm{Null}([A,A,-A])$.
\item \emph{Lemma~A.23} concerns only $X^{(1)}$ and is unchanged.
\item \emph{Lemma~A.24}, the only scalar step, becomes a trace bound. For $k\in\{2,3\}$ and each
$j$, $\frac{tw}{5R}I\preceq C^{(k)}_j\preceq\frac{tw}{R}I$ gives
$C^{(k)}_j\bullet Z^{(k)}_j\le wt'|J_j|$ and $C^{(k)}_j\bullet X^{(k)}_j\ge\frac{tw}{5R}\tr X^{(k)}_j$.
Also $S\bullet Z\ge0$. Approximate centrality, $\|X^{1/2}SX^{1/2}/t'-wI\|_F\le w/16$, gives
$S\bullet X\le\frac{17}{16}wt'|J_j|$. Hence
$\sum_j\langle C^{(k)}_j-S^{(k)}_j,Z^{(k)}_j-X^{(k)}_j\rangle\le3wLR\,n'-\frac{tw}{5R}\sum_j\tr X^{(k)}_j$.
\item \emph{Lemma~A.25} becomes $\sum_{j,k\in\{2,3\}}\tr X^{(k)}_j\le30(n'+\kappa'^2)\frac{LR}{t}R$.
\item \emph{Lemma~A.26} uses only
$\|X^{\mathrm{new}}-X^{(1)}\|_F\le\sum_j(\tr X^{(2)}_j+\tr X^{(3)}_j)$, which holds for PSD
matrices, and the bound $\nabla^2\phi_i(x^{(1)})\preceq9\nu_i^2/\eta^2$ of DLY21's Lemma~A.22,
which concerns $X^{(1)}$ only and holds for any barrier restricted to a line.
\end{itemize}
One constant changes. Lemma~A.25 now gives $\eta\ge r/(96(\kappa+\kappa^2))$ instead of
$r/(96(n+\kappa^2))$. The choice of $t$ absorbs this, because
$(n'+\kappa'^2)(\kappa+\kappa^2)\le2(n'+\kappa')^4$. The remaining steps are identical.
\end{proof}

\end{document}